\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdfauthor={Ivan Pavlov},
  pdftitle={Real bounds and convergence for period doubling of C² unimodal maps}}

\newcommand{\C}{\mathbb C}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Real bounds and convergence for $C^2$ period doubling]{Real bounds and convergence for period doubling\\
of $C^2$ unimodal maps}
\author[Ivan Pavlov]{Ivan Pavlov\,\orcidlink{0009-0007-8035-9871}}
\date{4 January 2027}
\subjclass[2020]{Primary 37E20, Secondary 37E05}
\keywords{Period doubling, unimodal maps, renormalization, real a priori bounds,
cross-ratio distortion, Feigenbaum fixed point}
\begin{document}
\begin{abstract}
For every infinitely period-doubling $C^2$ unimodal map with a
nondegenerate quadratic critical point, the renormalizations converge
in $C^2$ to the analytic Feigenbaum--Coullet--Tresser fixed point.
In particular, this fixed point is the only periodic point of
period-doubling renormalization in this class.

The main difficulty is to obtain real a priori bounds. Near the critical
point, placed at $0$, the density $(\log|P'(x)/x|)'$ can fail to be
absolutely integrable. We control the increase of a log cross ratio
by integrating a majorant over a single adjacent gap. Following the
gaps through two successive levels shows that the distortion measure
of the noncentral pieces tends to zero. This gives real bounds and
then $C^2$ precompactness in the original coordinate. For each
bi-infinite limit orbit we approximate inverse branches by compositions
of affine maps and square roots to obtain uniform holomorphic extensions
on slit planes. Sullivan's convergence theorem and McMullen's comparison
estimate then identify the limit.
\end{abstract}
\maketitle

\section{Introduction and main result}\label{sec:intro}

\subsection{Background and motivation}
Feigenbaum \cite{Fei78,Fei79} and Coullet and Tresser \cite{CT78}
related universal scaling in period-doubling cascades to a fixed point
of renormalization. For analytic maps, Campanino and Epstein
\cite{CE81} proved existence, and Lanford \cite{Lan82} gave a
computer-assisted proof of existence and hyperbolicity.
For the subsequent theory of bounded combinatorics, including
Sullivan's convergence theorem, McMullen's rigidity theory and
Lyubich's hyperbolicity theorem \cite{Lyu99}, see
\cite[Sects.~1--2]{dFdMP06}. In finite smoothness the hyperbolic
picture holds for $C^{2+\alpha}$ maps with $\alpha$ sufficiently
close to $1$ \cite[Theorem~2.5]{dFdMP06}.

At lower regularity Chandramouli, Martens, de Melo and Tresser
\cite{CMMT09} distinguish three phenomena.
\begin{itemize}[leftmargin=*]
\item For $C^{2+|\cdot|}$ maps, uniform convergence to the analytic
fixed point still holds, but can be slower than exponential
\cite[Theorems~1.4--1.5]{CMMT09}.
\item For $C^2$ maps they give arbitrarily slow lower bounds on the
distance to the fixed point and deduce failure of hyperbolicity
\cite[Theorem~1.2 and Corollary~1.3]{CMMT09}. Their introduction
raises the question of uniqueness in this class.
\item In $C^{1+\mathrm{Lip}}$ there are other fixed points with a
quadratic tip, and renormalization has infinite
topological entropy \cite[Theorems~1.6--1.7]{CMMT09}.
\end{itemize}
We prove that $\mathcal R^n U\to U_*$ in $C^2([0,1])$ for every
infinitely doubling map $U$ in the quadratic $C^2$ class defined below.
Here $\mathcal R$ is period-doubling renormalization on the orbit interval
and $U_*$ is its analytic fixed point. This answers the uniqueness question.
We obtain no uniform rate of convergence.

\subsection{The \texorpdfstring{$C^2$}{C2} obstruction}
For a map $x\mapsto\Phi(x^2)$ with a $C^2$ diffeomorphism $\Phi$,
the outside factor is part of the regularity hypothesis. For instance,
de Melo and Pinto \cite[Sects.~1--2]{dMP99} allow a $C^2$ change
of the input coordinate before squaring and work with such factored
maps after normalization. The distinction between the two spaces,
even for symmetric maps, is explicit in \cite[Sect.~2.1]{dFdMP06}.

For a general $C^2$ map $P$ with critical point at $0$ and $P''(0)<0$, the
natural symmetrizing coordinate
\[
 y=Y(x)=\operatorname{sgn}(x)\sqrt{P(0)-P(x)}
\]
is a $C^1$ bi-Lipschitz change of variable that need not be $C^2$.
There is also a distortion problem. After factoring out the
quadratic fold, the nonlinearity density $(\log|P'(x)/x|)'$ need not be
absolutely integrable near $0$. For instance, take
\[
 P(x)=P(0)-x^2\Bigl(1+\frac{\sin s}{s}\Bigr),\qquad s=\log\frac{1}{|x|},
\]
for $s$ large. The first two derivatives of $P$ extend continuously to $0$
with $P'(0)=0$ and $P''(0)=-2$, yet
\[
 \frac{d}{ds}\log\left|\frac{P'(x)}{x}\right|
 =\frac{2\cos s+\sin s}{2s}+O(s^{-2})
\]
has divergent absolute integral as $s\to\infty$. Indeed the numerator
of the leading term has positive mean absolute value over a period.
On either side of zero the substitution $x=\pm e^{-s}$ gives
\[
 \int_{0<\pm x<e^{-S}}\left|\frac{d}{dx}\log\left|\frac{P'(x)}x\right|\right|\,dx
 =\int_S^\infty\left|\frac{d}{ds}\log\left|\frac{P'(\pm e^{-s})}{\pm e^{-s}}\right|\right|\,ds
 =\infty
\]
for all sufficiently large $S$. This local example
illustrates the regularity issue alone. We make no dynamical claim
about it.

The proof exploits the sign of the cross-ratio change under squaring.
When the middle interval extends over many scales, the square decreases
the log cross ratio by an amount proportional to its logarithmic length.
This decrease can absorb the effect of the nonintegrable density on
the middle interval. The remaining cost can be charged to a gap that disappears at the
next subdivision. Its pullbacks have disjoint interiors, so their
costs add up to at most a constant times the mass removed.

\subsection{Statement of the main result}
We adopt the orbit-interval normalization of \cite[Sect.~1]{CMMT09}. Let
$U\colon[0,1]\to[0,1]$ be a $C^2$ unimodal map with a unique critical point
$c_U\in(0,1)$, $U''(c_U)<0$, $U(c_U)=1$, and $U(1)=0$. A period doubling is
possible if
\[
 c_U\in I=[U^2(c_U),U^4(c_U)],\qquad U(I)=[U^3(c_U),1],\qquad
 I\cap U(I)=\varnothing .
\]
Then the period-doubling renormalization of $U$ is $\mathcal R U=S^{-1}U^2 S$,
where $S\colon[0,1]\to I$ is the decreasing affine bijection. Infinite doubling
means that $\mathcal R$ can be applied indefinitely, producing unimodal maps
with interior critical points at every level. We write $U_*$ for the
real-analytic fixed point of $\mathcal R$ with a quadratic critical point
\cite[Theorem~1.1]{CMMT09}.

For a $C^2$ self-map $P$ of a compact interval containing $0$ in its interior
with $P'(0)=0$, $P''(0)<0$, and $P'\ne0$ elsewhere, the condition that $P$ has
infinite doubling on its orbit interval means that $P^2(0)<0<P(0)$, the orbit
interval $[P^2(0),P(0)]$ is mapped into itself by $P$, and the conjugate of
$P|_{[P^2(0),P(0)]}$ under the increasing affine identification with $[0,1]$ is
infinitely doubling. Denote this conjugate by $U$.

We use two normalizations of each return. The orbit-interval normalization
fixes the two endpoints and gives $\mathcal R^n U$. For the proof it is
convenient to fix the critical point at $0$ and its image at $1$ instead.
The unscaled map $P$ may have any positive critical value. Put
\[
 \begin{gathered}
 q_n=2^n,\qquad P_n(x)=(-1)^n P^{q_n}((-1)^n x),\\
 h_n=P_n(0),\qquad k_n=\frac{h_{n+1}}{h_n},\qquad f_n(x)=\frac{P_n(h_n x)}{h_n}.
 \end{gathered}
\]
Here $h_n>0$ for all $n\ge0$ by the alternating orientation in the definition.
In these coordinates the orbit interval at level $n$ is $[-k_n,1]$ with
$f_n(0)=1$ and $f_n(1)=-k_n$, so $f_n|_{[-k_n,1]}$ is affinely conjugate to
$\mathcal R^n U$. Explicitly, with $L_n(t)=(1+k_n)t-k_n$,
\[
  (\mathcal R^n U)(t)=L_n^{-1}\bigl(f_n(L_n(t))\bigr) \qquad(0\le t\le1).
\]
We write $[-p_*,1]$ for the corresponding orbit interval of
$U_*$, and $f$ for the expression of $U_*$ in this coordinate, extended evenly from $[0,1]$ to $J=[-1,1]$.
We will see that $0<p_*<1$ and that this even extension agrees with
the original analytic profile on $[-p_*,1]$.

\begin{theorem}[Real bounds and convergence]\label{thm:allprofiles}
Let $P$ be a $C^2$ self-map of a compact interval with $0$ in its interior,
$P'(0)=0$, $P''(0)<0$, and $P'\ne0$ elsewhere. Assume that $P$ undergoes
infinite period doubling on its orbit interval $[P^2(0),P(0)]$.

\smallskip
\noindent\emph{Convergence.} In the two normalizations we have
\[
 \mathcal R^n U\longrightarrow U_*\quad\text{in }C^2([0,1]),\qquad
 k_n\longrightarrow p_*,\qquad f_n\longrightarrow f\quad\text{in }C^2(J).
\]
For each fixed $1\le T<1/p_*$ the maps $f_n$ are eventually defined
on $[-T,T]$ and converge there in $C^2$ to $x\mapsto -f(f(-p_*x))/p_*$.

\smallskip
\noindent\emph{Real bounds.} In the symmetric coordinate of Section~\ref{sec:geometry}, the successive radii $r_n$
of the enlarged central intervals satisfy the real a priori bounds
\begin{equation}\label{eq:ratios}
 0<\inf_n\frac{r_{n+1}}{r_n}\le\sup_n\frac{r_{n+1}}{r_n}<1.
\end{equation}
Write $X_n=(-1)^n h_n[-k_n,1]$ and $X_{i,n}=P^i(X_n)$ for $1\le i<q_n$.
The inverses of $P^{q_n-i}\colon X_{i,n}\to X_n$ have uniformly bounded
derivative distortion on $X_n$. That is, the ratio of the maximum to the
minimum absolute derivative is bounded independently of $i$ and $n$.
The bounds may depend on $P$.
\end{theorem}

\begin{corollary}\label{cor:unique}
Every periodic point of $\mathcal R$ in the stated $C^2$ class is $U_*$.
\end{corollary}
\begin{proof}
A periodic sequence converging to $U_*$ is constant.
\end{proof}

As an application, Corollary~\ref{cor:response} describes the effect
of lowering the critical value by a fraction $t$ of the length of
$X_{1,n}$. For a perturbation supported sufficiently close to the
critical point, the normalized return as a function of $t$ converges
in $C^2([0,1])$ to $t\mapsto f(\sqrt t)$.

\subsection{Overview of the proof}
There are two obstacles. The distortion estimate must work before
we know how the central intervals shrink. Later, the compactness
argument must retain two derivatives even though the change of
coordinates that makes the map even may have only one.

\smallskip
\noindent\emph{From gaps to real bounds (Sections~\ref{sec:geometry}--\ref{sec:realbounds}).}
At level $n$ we enlarge the $2^n$ orbit intervals to intervals whose
boundaries map to boundaries. Write $A_n=[-r_n,r_n]$ for the central one
in the symmetric coordinate, and $E_n$ for the union of the others.
On passing to the next level we remove gaps from $E_n$ and add
one new interval from $A_n$ (Figure~\ref{fig:intervals}).

Let $x_n$ be the mass of $E_n$ for the distortion measure $\tilde\nu$
defined in Section~\ref{sec:cross}. Write $\lambda_n$ for the mass
removed and $\alpha_n=1-r_{n+1}/r_n$ for the relative width of the
left gap in $A_n$. The proof turns on two estimates, valid for large $n$,
\[
 \begin{aligned}
 x_{n+1}&\le x_n-\tfrac12\lambda_n+o(1)\alpha_n,\\
 \lambda_n+\lambda_{n+1}&\ge c\,\alpha_n\min(1,x_n).
 \end{aligned}
\]
The first limits what the new interval can add. For the second,
we extend the inverse branches so that the two margins of one
interval are gaps removed at consecutive levels. A cross ratio
then sees both losses at once. Since $\sum_n\alpha_n=\infty$,
these estimates force $x_n\to0$ (Theorem~\ref{thm:measurezero}).
Only now do we bound the ratios $r_{n+1}/r_n$ away from $0$ and $1$.

\smallskip
\noindent\emph{From real bounds to convergence (Section~\ref{sec:convergence}).}
In the original coordinate, separate the first iterate, which tends
to a square after normalization, from the remaining diffeomorphic
iterates. The contributions to the logarithmic derivative from
descendants of old noncentral pieces decay geometrically. The
remaining terms give $C^2$ compactness of the normalized branches.
Consequently every bi-infinite limit orbit has the form
$g_i(x)=\Phi_i(x^2)$ with uniformly controlled $C^2$ diffeomorphisms
$\Phi_i$, even though we had no such factorization for $P$ at the tip.

Going back $m$ levels, we approximate $\Phi_i^{-1}$ by compositions
of affine maps and signed square roots on a common slit plane.
This yields a uniform complex neighborhood for the $g_i$.
Sullivan's theorem applied to a limit of backward translates brings
the orbit close to the analytic fixed point at arbitrarily negative
times. McMullen's comparison estimate from those times identifies
every $g_i$ with the fixed point.

\section{The geometry of the cycle}\label{sec:geometry}

\subsection{Symmetrizing coordinates and nested intervals}
Extend $P$ from its original compact domain to all of $\R$ by taking
$P'(x)/x$ to be constant on each tail outside the domain, matching the value
and first derivative of $P$ at both endpoints. The resulting extension is $C^1$
and piecewise $C^2$ (hence $C^{1,1}$), with $(\log|P'(x)/x|)'=0$ on both tails
and possible jump discontinuities in $P''$ only at the two endpoints of the
original domain. Define
\[
 y=Y(x)=\operatorname{sgn}(x)\sqrt{P(0)-P(x)},\qquad H=YPY^{-1}.
\]
Because $P'(0)=0$, $P''(0)<0$, and $P'(x)/x$ is bounded above and below by
negative constants on $\R$, $Y\colon\R\to\R$ is a $C^1$ bi-Lipschitz
diffeomorphism with $Y'(0)=\sqrt{-P''(0)/2}>0$. In the $y$-coordinate,
$H(y)=Y(P(0)-y^2)$ is even and $C^1$. We use $y$ exclusively for interval
geometry (where ``diffeomorphism'' means $C^1$ diffeomorphism). All
second-order differentiations will be performed in the original coordinate $x$
on the orbit intervals inside the original $C^2$ domain of $P$.

Thus three coordinates occur below. The original coordinate $x$ is
used for derivatives and distortion. The coordinate $y=Y(x)$ is
used to draw symmetric intervals. At level $n$ we reflect the
$y$-axis when $n$ is odd, so that the return has a maximum at zero.
An interval $D$ written in this last coordinate represents $(-1)^n D$
in $y$ and $Y^{-1}((-1)^n D)$ in $x$.

Write $q_n=2^n$, $H_n(y)=(-1)^n H^{q_n}((-1)^n y)$, $a_n=H_n(0)$, and
$d_n=H_n(a_{n+1})$. Thus $a_n=|Y((-1)^nh_n)|$ is the height of
the return measured in the reflected coordinate. We first establish the ordering of the points in the orbit
hulls for every $n\ge0$. In the coordinate of $H_n$, the level-$n$ orbit hull
is $[-a_{n+1},a_n]$, with $a_n>0$ and $a_{n+1}>0$ by infinite doubling. By
unimodality and symmetry, $H_n$ is even, strictly increasing on $[-a_{n+1},0]$,
and strictly decreasing on $[0,a_n]$, with $H_n(0)=a_n$ and
$H_n(a_n)=-a_{n+1}$. At level $n$, the central doubling subinterval
$[-a_{n+1},a_{n+2}]$ and its image under $H_n$ are disjoint, with the image to
the right of the central subinterval. In particular,
$d_n=H_n(a_{n+1})=H_n(-a_{n+1})>0$. If $a_{n+1}\ge a_n$, then $-a_n\in[-a_{n+1},0]$ and
monotonicity there gives
$0<d_n=H_n(-a_{n+1})\le H_n(-a_n)=-a_{n+1}$, a contradiction.
Thus $a_{n+1}<a_n$. Applying the same inequality at level $n+1$ gives
$a_{n+2}<a_{n+1}$. Consequently, the central subinterval $[-a_{n+1},a_{n+2}]$
maps onto $[d_n,a_n]$, and $[d_n,a_n]$ maps back onto $[-a_{n+1},a_{n+2}]$. In
particular $H_n(d_n)=a_{n+2}$. Disjointness gives $a_{n+2}<d_n$.
If $d_n\le a_{n+1}$, monotonicity on $[0,a_n]$ would give
$a_{n+2}=H_n(d_n)\ge H_n(a_{n+1})=d_n$. Thus $d_n>a_{n+1}$.
Since $H_n(a_{n+1})=d_n$ and $H_n(d_n)<d_n$, there is a unique fixed point
$r_{n+1}\in(0,a_n)$, and it satisfies
\[
 0<a_{n+2}<a_{n+1}<r_{n+1}<d_n<a_n.
\]

Now choose $r_0>a_0$ such that $H(r_0)=-r_0$. Such a point exists because
$H(a_0)=-a_1>-a_0$, while $P(x)=-C_\pm x^2+O(|x|)$ on the tails yields
$Y(x)\sim\sqrt{C_\pm}x$ and $H(y)=Y(P(0)-y^2)\sim -\sqrt{C_-}\,y^2$, so
$H(y)/y\to-\infty$ as $y\to+\infty$. Set $A_n=[-r_n,r_n]$. We claim that for
all $n\ge0$,
\begin{equation}\label{eq:ordering}
 \begin{gathered}
 H_n(r_n)=-r_n,\qquad H_n(a_n)=-a_{n+1},\qquad H_n(d_n)=a_{n+2},\\
 0<a_{n+2}<a_{n+1}<r_{n+1}<d_n<a_n<r_n,
 \end{gathered}
\end{equation}
and $H_n$ is even with $H_n'<0$ on $(0,r_n]$. For $n=0$ this holds by
choice of $r_0$ and the ordering above. Assuming it at level $n$, the map
$H_n$ maps $[0,r_{n+1}]$ strictly decreasingly onto $[r_{n+1},a_n]\subset(0,r_n]$,
where $H_n$ is again strictly decreasing. Hence
$H_{n+1}(y)=-H_n^2(y)$ is even and strictly decreasing on $[0,r_{n+1}]$, with
$H_{n+1}(r_{n+1})=-H_n(r_{n+1})=-r_{n+1}$. The chain rule
gives $H_{n+1}'<0$ on $(0,r_{n+1}]$ since both derivative factors
of $H_n^2$ are negative there. Together with $a_{n+1}<r_{n+1}$
from the orbit-hull ordering at level $n$, this completes the induction.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0, >=stealth]
  \draw[thick] (-6.1,0) -- (7.3,0);


  \fill[black!12] (-5.80,-0.13) rectangle (-2.70,0.13);
  \fill[black!12] (5.00,-0.13) rectangle (5.80,0.13);

  \foreach \x/\lbl in {
    -5.80/$-r_n$,
    -2.70/$-r_{n+1}$,
    -1.65/$-a_{n+1}$,
     0.00/$0$,
     0.75/$a_{n+2}$,
     1.65/$a_{n+1}$,
     2.70/$r_{n+1}$,
     3.50/$d_n$,
     4.25/$a_n$,
     5.00/$u_n$,
     5.80/$r_n$,
     6.90/$r_{n-1}$
  }{
    \draw (\x,0.13) -- (\x,-0.13);
    \node[anchor=base, font=\scriptsize] at (\x,-0.46) {\lbl};
  }

  \draw[|<->|, thick] (-1.65,0.55) -- (4.25,0.55)
    node[midway, fill=white, inner sep=2.5pt, font=\scriptsize] {$[-a_{n+1},a_n]$};
  \draw[|<->|, thick] (-5.80,1.15) -- (5.80,1.15)
    node[midway, fill=white, inner sep=2.5pt, font=\scriptsize] {$A_n=[-r_n,r_n]$};
  \draw[|<->|, thick] (-5.80,1.75) -- (6.90,1.75)
    node[midway, fill=white, inner sep=2.5pt, font=\scriptsize] {$A_n^+=[-r_n,r_{n-1}]$};

  \draw[|<->|, thick] (-2.70,-1.02) -- (2.70,-1.02)
    node[midway, fill=white, inner sep=2.5pt, font=\scriptsize] {$A_{n+1}$};
  \draw[|<->|, thick] (2.70,-1.02) -- (5.00,-1.02)
    node[midway, fill=white, inner sep=2.5pt, font=\scriptsize] {$B_n$};
  \draw[|<->|, thick] (2.70,-1.65) -- (5.80,-1.65)
    node[midway, fill=white, inner sep=2.5pt, font=\scriptsize] {$B_n^+=[r_{n+1},r_n]$};
\end{tikzpicture}
\caption{Schematic ordering of points and intervals in the level-$n$ symmetric
coordinate $y$ (for $n\ge1$). The shaded intervals $[-r_n,-r_{n+1}]$ and
$[u_n,r_n]$ are the gaps removed from $A_n$ when subdividing into the two
level-$(n+1)$ children $A_{n+1}$ and $B_n$.}\label{fig:intervals}
\end{figure}

Using the actual coordinate of $H$, number the level-$n$ orbit-interval cycle
$I_{i,n}$, $1\le i\le q_n$, ending with
$I_{q_n,n}=(-1)^n[-a_{n+1},a_n]$ and starting with $I_{1,n}=H(I_{q_n,n})$.
They map onto one another cyclically. Enlarge them to $A_{i,n}$ by pulling
$A_{q_n,n}=A_n$ back along the cycle to time $1$. We verify inductively that
these intervals have pairwise disjoint interiors, that each noncentral piece
maps diffeomorphically onto the next, and that $H(A_n)\subset A_{1,n}$.
For $n=0$ the only piece is $A_{1,0}=A_0$, and $H(A_0)=[-r_0,a_0]\subset A_0$.
To subdivide at level $n$, take inside
$A_n$ (in the coordinate of $H_n$) the two intervals
\[
 A_{n+1}=[-r_{n+1},r_{n+1}],\qquad B_n=[r_{n+1},u_n],\qquad H_n(u_n)=-r_{n+1},
\]
where $a_n<u_n<r_n$ since $H_n(a_n)=-a_{n+1}>-r_{n+1}>-r_n=H_n(r_n)$
(Figure~\ref{fig:intervals}). For $1\le i\le q_n$, pull $(-1)^n B_n$ and
$A_{n+1}$ back from $A_n$ to $A_{i,n}$ to obtain $A_{i,n+1}$ and
$A_{i+q_n,n+1}$ respectively.

It remains to check the steps out of the two children of $A_n$.
By induction both images lie in $A_{1,n}$, where the next $q_n-1$
steps give a diffeomorphism onto $A_n$. Since $0\notin B_n$, the
first step on $(-1)^n B_n$ is itself a diffeomorphism onto its image.
The identity $H_n(B_n)=A_{n+1}$ therefore gives
$H((-1)^n B_n)=A_{1+q_n,n+1}$. Similarly,
$H_n(A_{n+1})=[r_{n+1},a_n]\subset B_n$ gives
$H(A_{n+1})\subset A_{1,n+1}$. This completes the induction.

At every level the two endpoints of $A_n$ map to the same endpoint
of $A_{1,n}$, while $H(0)$ lies in its interior. Indeed, the
diffeomorphism $H^{q_n-1}\colon A_{1,n}\to A_n$ sends these images,
in level-$n$ coordinates, to $H_n(\pm r_n)=-r_n$ and $H_n(0)=a_n<r_n$,
respectively. Replacing $A_{n+1},B_n$ by
the central and side orbit intervals yields the corresponding subdivision of
the $I_{i,n}$. Notice that indices of descendants of $A_{i,n}$ reduce to $i$
modulo $q_n$.

Set $E_n=\bigcup_{1\le i<q_n}A_{i,n}$. Up to endpoints, $E_{n+1}$ consists of
the level-$(n+1)$ children contained in $E_n$ together with the new interval
$(-1)^n B_n$. In particular, every noncentral interval $A_{i,n}$ ($1\le i<q_n$)
descends from some $(-1)^j B_j$ with $0\le j<n$, and therefore lies in the
annulus $r_{j+1}\le |y|\le r_j$.

\subsection{Extended branches}\label{sec:extendedbranches}
The two children in Figure~\ref{fig:intervals} leave a gap at each end
of their parent. We now extend each child to the adjacent endpoint.
The extended children fill the parent, and the extra parts are
exactly the two gaps. This is how we will recognize the mass removed
at level $n$ while working with branches at level $n+1$.

For $n\ge1$, let $A_n^+=[-r_n,r_{n-1}]$ in the coordinate of $H_n$. In the
coordinate of $H_{n-1}$ this is $[-r_{n-1},r_n]$, and
\[
 A_{n-1}=A_n^+\cup B_{n-1}^+,\qquad
 B_{n-1}^+=[r_n,r_{n-1}]=B_{n-1}\cup[u_{n-1},r_{n-1}].
\]
The map $H_{n-1}$ is a decreasing $C^1$ diffeomorphism from $(0,r_{n-1}]$ onto
$[-r_{n-1},a_{n-1})$. Since $H_{n-1}(r_n)=r_n$ and
$H_{n-1}(r_{n-1})=-r_{n-1}$, it maps $B_{n-1}^+$ onto $A_n^+$ and sends
$B_{n-1}$ onto $A_n$. In the actual coordinate of $H$, $A_n^+$
denotes $(-1)^n[-r_n,r_{n-1}]$ and $B_{n-1}^+$ denotes
$(-1)^{n-1}[r_n,r_{n-1}]$.

Define $A_{i,n}^+$ for $1\le i<q_n$ by the following rules.
\begin{itemize}[leftmargin=*]
\item For $1\le i<q_{n-1}$, let $A_{i,n}^+$ be the preimage of $B_{n-1}^+$
under the diffeomorphic branch of $H^{q_{n-1}-i}$ from $A_{i,n-1}$ onto
$A_{n-1}$.
\item For $i=q_{n-1}$, set $A_{q_{n-1},n}^+=B_{n-1}^+$.
\item For $i=q_{n-1}+j$ with $1\le j<q_{n-1}$, let $A_{i,n}^+$ be the preimage
of $A_n^+$ under the branch of $H^{q_{n-1}-j}$ from $A_{j,n-1}$ onto $A_{n-1}$.
\end{itemize}
These intervals have the following properties.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $A_{i,n}\subset A_{i,n}^+$, and $H^{q_n-i}$ maps $A_{i,n}^+$
diffeomorphically onto $A_n^+$, carrying $A_{i,n}$ to $A_n$.
\item The intervals $A_{i,n}^+$ ($1\le i<q_n$) have pairwise disjoint
interiors, and $A_{j,n}^+\cup A_{j+q_{n-1},n}^+=A_{j,n-1}$ for
$1\le j<q_{n-1}$.
\item For each $1\le i<q_n$ there is an index $0\le j<n$ such that
\[
 A_{i,n}^+\subset\{y:r_{j+1}\le |y|\le r_j\}.
\]
\end{enumerate}
Indeed, the three cases are consecutive preimages of $A_n^+$ along one orbit of
intervals, and (b) is the pullback of $A_{n-1}=A_n^+\cup B_{n-1}^+$. Thus the
union of the $A_{i,n}^+$ ($1\le i<q_n$) is $E_{n-1}\cup B_{n-1}^+$, and none of
them meets the interior of $A_n$.

For (c), first take $i=q_{n-1}$. In the actual coordinate of $H$,
$A_{i,n}^+=(-1)^{n-1}[r_n,r_{n-1}]$, so we take $j=n-1$.
This covers the only index when $n=1$. For every other $i$, let
$p$ be its residue modulo $q_{n-1}$, with $1\le p<q_{n-1}$.
By (b), the entire extended interval $A_{i,n}^+$ lies in the
noncentral parent $A_{p,n-1}$. By the last paragraph of the
preceding subsection, this parent lies in a single annulus with
$0\le j<n-1$.

At a fixed level $n$, write $F_i\colon A_n^+\to A_{i,n}^+$ for the inverse
branch in (a), and let $F_{q_n}$ be the identity on $A_n^+$.
For $0\le s<t\le r_n$ we have
\[
 H([s,t])\subset H(A_n)\subset A_{1,n}\subset A_{1,n}^+,\qquad
 H^{q_n-1}(H([s,t]))=(-1)^n H_n([s,t]),
\]
where the last equality uses evenness of $H$. Thus the inverse
branch selected by the cycle satisfies
\[
 F_1\bigl((-1)^n H_n([s,t])\bigr)=H([s,t]).
\]
In the original $x$-coordinate this last interval is
$[P(0)-t^2,P(0)-s^2]$.

\section{Cross ratios and distortion}\label{sec:cross}

\subsection{Cross-ratio defect and Koebe distortion}
For a compact interval $T$ and a compact interval $M$ in its interior, let
$L,R$ be the two connected components of $T\setminus M$ and define the cross
ratio
\[
 \operatorname{cr}(T,M)=\frac{|L|\,|R|}{|M|\,|T|}.
\]
For a $C^1$ embedding $F$ of a compact interval $I$ with $F'\ne0$, let
$\operatorname{def}(F,I)\ge0$ be the least number such that
\[
 \operatorname{cr}(F(T),F(M))\ge e^{-\operatorname{def}(F,I)}\operatorname{cr}(T,M)
 \qquad\text{for all }M\subset\operatorname{int}(T)\subset I.
\]
In part~(c) of the following lemma, $J=[-1,1]$. The same bound holds on any
compact interval by affine rescaling about its midpoint.

\begin{lemma}\label{lem:cross}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\operatorname{def}(F\circ G,I)\le\operatorname{def}(G,I)+\operatorname{def}(F,G(I))$.
\item $\operatorname{def}(F,I)\le2\operatorname{osc}_I\log|F'|$. The defect is
$0$ for affine maps and for the inverse of $x\mapsto(x-x_0)^2$ on either side
of $x_0$.
\item If $F$ is defined on $J=[-1,1]$ and $0<\delta<1$, then on $(1-\delta)J$
one has
\[
 \sup_{(1-\delta)J}|F'|
 \le 64\,\delta^{-2}e^{2\operatorname{def}(F,J)}\inf_{(1-\delta)J}|F'|.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is immediate. For the first assertion of~(b), each of the four lengths
in $\operatorname{cr}(T,M)$ is multiplied by a value of $|F'|$ on $I$. For the
square, set $x_0=0$, $T=[t,t']$, and $M=[m,m']$ with $0\le t<m<m'<t'$. The map
$x\mapsto x^2$ multiplies $\operatorname{cr}(T,M)$ by
$(t+m)(m'+t')/((m+m')(t+t'))$, which is at most $1$ because
\[
 (m+m')(t+t')-(t+m)(m'+t')=(m'-t)(t'-m)>0.
\]
Hence its inverse does not decrease cross ratios.

For~(c), set $D=\operatorname{def}(F,J)$ and $J_*=(1-\delta/2)J$. For
$x\in(1-\delta)J$, take $T=J_*$ and let $M$ shrink to $x$. Since
$|L|,|R|\ge\delta/2$ in the limit,
\[
 |F'(x)|\le e^D\Bigl(\frac{1}{|L|}+\frac{1}{|R|}\Bigr)
 \frac{|F(L)|\,|F(R)|}{|F(T)|}
 \le\frac{4}{\delta}\,e^D |F(J_*)|.
\]
For the lower bound, given $x\in(1-\delta)J$, let $M=[x,1-\delta/2]$ (which has
length at least $\delta/2>0$), $R=[1-\delta/2,1]$, and let $L$ shrink to $x$
from the left. Since $|R|=\delta/2$, $|M|\le2$, $|T|\le2$, and
$|F(T)|/|F(R)|\ge1$, this gives
\[
 |F'(x)|\ge e^{-D}\,\frac{|R|}{|M|\,|T|}\,\frac{|F(M)|\,|F(T)|}{|F(R)|}
 \ge\frac{\delta}{8}\,e^{-D}|F(M)|.
\]
By symmetry, the same inequality holds with $[-1+\delta/2,x]$ in place of $M$.
Adding the two gives $|F'(x)|\ge\frac{\delta}{16}e^{-D}|F(J_*)|$ on
$(1-\delta)J$, and comparing the upper and lower bounds completes the proof.
\end{proof}

\subsection{The measure of distortion}
From now on, lengths and cross ratios are measured in the original coordinate
$x$ unless otherwise specified, identifying intervals in $y$ with their
preimages under $Y$. Let $\omega(t)$ be the essential supremum over
$0<|x|\le t$ of $|x|\,|(\log|P'(x)/x|)'|$. Because $P$ is $C^2$ on its original
domain with $P'(0)=0$ and $P''(0)<0$, we have $xP''(x)/P'(x)\to1$ as $x\to0$,
so $\omega(t)\to0$ as $t\to0$. Moreover, $(\log|P'(x)/x|)'=0$ on both tails of
the extension, so $\omega$ is bounded on $(0,\infty)$.

We need two monotonicity properties. The weight per unit of
logarithmic length should decrease as we approach zero. The
weight per unit of ordinary length should increase in that direction,
so that a gap nearer zero can pay for an equally long interval
farther away. Both properties hold for the majorant
\[
 \tilde\omega(t)=t\sup_{s\ge t}\frac{\omega(s)}{s},
\]
and let $\tilde\nu$ be the measure with density $\tilde\omega(|x|)$ with
respect to $d\ell=dx/|x|$, that is, $d\tilde\nu(x)=\tilde\omega(|x|)\,dx/|x|$.
Then $\tilde\omega$ is bounded and nondecreasing, $\tilde\omega(t)/t$ is
nonincreasing, and $\tilde\omega(t)\to0$ as $t\to0$ (splitting the supremum at
$s=\sqrt{t}$). The points $r_n,a_n,u_n$ and the intervals $A_{i,n},B_n,E_n$
remain defined in the coordinate $y$. Since $Y$ is bi-Lipschitz on $\R$,
lengths, $\ell$-measures, and cross ratios in $x$ and $y$ differ by bounded
factors depending only on $P$. For a compact interval $T$ on one side of $0$
with largest absolute value $d$, define
\[
 v(T)=\tilde\omega(d)\min(1,\ell(T)).
\]
This quantity is monotone in $T$, and $v(T)\le2\tilde\nu(T)$. Indeed, the
Lebesgue density $\tilde\omega(|x|)/|x|$ of $\tilde\nu$ is at least
$\tilde\omega(d)/d$ on $T$, so $\tilde\nu(T)\ge(\tilde\omega(d)/d)|T|$, while
$|T|/d=1-e^{-\ell(T)}\ge\frac{1}{2}\min(1,\ell(T))$.

\begin{lemma}\label{lem:step}
There is an absolute constant $\omega_*>0$, and for each $\Lambda_0>0$ a
constant $C$ depending only on $\Lambda_0$ and $\sup\tilde\omega$, with the
following property. Let $T$ be a compact interval disjoint from $0$, divided
into adjacent subintervals $J_1,M,J_2$ with $J_1$ closest to $0$. Suppose that
either $\tilde\omega\le\omega_*$ on $T$ or $\ell(T)\le\Lambda_0$. Put
\[
 \Delta=\log\operatorname{cr}(P(T),P(M))-\log\operatorname{cr}(T,M).
\]
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\Delta\le C\,v(T)$ and $\Delta\le C-\frac{3}{4}\ell(M)$.
\item If $G$ is either $J_1$ or $J_2$ and $|M|\le|G|$, then
$\Delta\le C\,\tilde\nu(G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We separate the change due to the square from that due to the
outside factor. In part~(a) the whole interval can contribute to
our upper bound. In part~(b) we must account for the same change
using only the chosen gap.

\smallskip
\noindent\emph{The contribution of the square.}
Reflecting the domain if needed, replace $P(x)$ by $P(-x)$ on this branch and
write $J_1=[a,b]$, $M=[b,b']$, $J_2=[b',d]$ with $0<a<b<b'<d$. Factor $P$ as
$x\mapsto x^2$ followed by a $C^1$, piecewise $C^2$ map $\Xi$ satisfying
$\log|\Xi'(x^2)|=\varphi(x):=\log|P'(x)/(2x)|$. Then
$\Delta=Q+\Delta_{\Xi}$, where
\[
 Q=\log\frac{(a+b)(b'+d)}{(b+b')(a+d)}
  =\log\Bigl(1-\frac{(b'-a)(d-b)}{(b+b')(a+d)}\Bigr)\le0,\qquad
 \Delta_{\Xi}=\log\frac{s(J_1)\,s(J_2)}{s(M)\,s(T)},
\]
and $s(I)$ denotes the mean of $e^\varphi$ on an interval $I$ with respect to
$d(x^2)$. The first expression for $Q$ gives
\[
 Q\le\log\frac{2b\cdot2d}{b'\cdot d}=\log 4-\ell(M).
\]
If $b'\ge2b$, then $(b'-a)/(b+b')\ge(b'-b)/(b+b')\ge1/3$ and
$(d-b)/(a+d)\ge(b'-b)/(b+b')\ge1/3$ (as $d\mapsto(d-b)/(a+d)$ is increasing for
$d>b>a$), so $Q\le\log(8/9)$. Combining the two regimes (for $b'/b\in[2,16]$
using $Q\le\log(8/9)$ and for $b'/b>16$ using $\log 4-\ell(M)\le-\frac{1}{2}\ell(M)$)
yields
\begin{equation}\label{eq:squaregain}
 Q\le -c_0\,\ell(M)\quad\text{whenever }\ell(M)\ge\log 2,\qquad c_0=\frac{1}{25}.
\end{equation}
We now fix $\omega_*=c_0/4=1/100$ for both parts of the lemma.

\emph{The contribution of the outside factor.}
The oscillation of $\varphi$ on any interval on this branch is at most its $\tilde\nu$-measure.
To control means on long intervals, let $I=[u,w]$ with $0<u<w$ and
$\epsilon=\tilde\omega(w)\le1$. For $x\in I$ we have
$|\varphi(x)-\varphi(w)|\le\epsilon\log(w/x)$. With respect to $d(x^2)$, the
mean of the decreasing function $(w/x)^\epsilon$ on $[u,w]$ is at most its mean
on $[0,w]$, which equals $(1-\epsilon/2)^{-1}\le e^\epsilon$, while the mean of
$(x/w)^\epsilon$ on $[u,w]$ is at least $(1+\epsilon/2)^{-1}\ge e^{-\epsilon}$.
Combining this with $|\log s(I)-\varphi(w)|\le\tilde\nu(I)\le\epsilon\ell(I)$
gives
\begin{equation}\label{eq:mean}
 |\log s(I)-\varphi(w)|\le v(I).
\end{equation}

\emph{Proof of~(a).} Suppose first that $\tilde\omega\le\omega_*$ on $T$.
Applying \eqref{eq:mean} to $J_1,M,J_2,T$ and noting that $J_2$ and $T$ share
the outer endpoint $d$, we obtain
\[
 \Delta_{\Xi}\le\varphi(b)-\varphi(b')+4v(T)\le\tilde\nu(M)+4v(T).
\]
If $\ell(M)\le1$, then $\tilde\nu(M)\le v(T)$. If $\ell(M)>1$, then
$\tilde\nu(M)\le\omega_*\ell(M)\le -Q$ by \eqref{eq:squaregain}. This gives
$\Delta\le C\,v(T)$, and the second bound in~(a) follows from
$Q\le\log 4-\ell(M)$ and $\tilde\nu(M)\le\omega_*\ell(M)\le\frac{1}{4}\ell(M)$.
If instead $\ell(T)\le\Lambda_0$, then
$\Delta_{\Xi}\le2\tilde\nu(T)\le2\max(1,\Lambda_0)v(T)$ and
$\ell(M)\le\Lambda_0$, so both bounds hold.

\emph{Proof of~(b).} Write $J$ for the other outer interval and
$U=G\cup M$. The assumption gives $|U|\le2|G|$. Let $\theta$ be the
fraction of the $d(x^2)$-measure of $T$ in $U$. The same averaging
argument works for either choice of $G$. Indeed,
\[
 s(T)=(1-\theta)s(J)+\theta s(U),
 \qquad
 \log\frac{s(J)}{s(T)}\le\theta\log\frac{s(J)}{s(U)}
\]
by concavity of the logarithm. As $\log(s(G)/s(M))\le\tilde\nu(U)$,
we have
\[
 \Delta_{\Xi}\le\tilde\nu(U)+\theta\log\frac{s(J)}{s(U)}.
\]
Thus even if $J$ is long, its contribution is weighted by the
fraction of $T$ occupied by $U$ in the squared coordinate.

\smallskip
\noindent\emph{The gap nearer zero, $G=J_1$.}
Here $U=[a,b']$ and $J=[b',d]$. The density
$\tilde\omega(x)/x$ is nonincreasing, so $\tilde\nu(M)\le\tilde\nu(G)$.
We can use $\log(s(J)/s(U))\le\tilde\nu(U)+\tilde\nu(J)$, because
\[
 \begin{aligned}
 \theta\tilde\nu(J)
 &\le\frac{((b')^2-a^2)(d-b')}{d^2-a^2}
       \frac{\tilde\omega(b')}{b'}\\
 &\le 2|U|\frac{\tilde\omega(b')}{b'}\le4\tilde\nu(G).
 \end{aligned}
\]
Together with $Q\le0$, these bounds prove the claim for $J_1$.

\smallskip
\noindent\emph{The gap farther from zero, $G=J_2$.}
Here $U=[b,d]$ and $J=[a,b]$. The density may be much larger on $J$
than on $G$. We compare both means to the value at their common
endpoint $b$. Put $\beta=\tilde\omega(b)(b-a)/b$. Then
\[
 \log s(U)\ge\varphi(b)-\tilde\nu(U),\qquad
 \log s(J)\le\varphi(b)+C\beta.
\]
For the second inequality use \eqref{eq:mean} and
$\min(1,\ell(J))\le2(b-a)/b$ when $\tilde\omega\le\omega_*$.
If $\ell(T)\le\Lambda_0$, use the oscillation bound and
$\ell(J)\le e^{\Lambda_0}(b-a)/b$ instead.
Now
\[
 \theta=\frac{d^2-b^2}{d^2-a^2}\le\frac{2|U|}{d-a},\qquad
 \beta\le\tilde\omega(b)\frac{d-a}{d},
 \qquad
 \theta\beta\le 2|U|\frac{\tilde\omega(d)}{d}\le4\tilde\nu(G).
\]
We are left with just the cost of the middle interval,
\begin{equation}\label{eq:farside}
 \Delta\le Q+2\tilde\nu(M)+C\tilde\nu(G).
\end{equation}

\noindent\emph{Absorbing the middle interval.} If
$\ell(M)\le\log 2$, then $b'\le2b$, so
$\tilde\nu(M)\le|M|\tilde\omega(b')/b\le2|M|\tilde\omega(b')/b'$, whereas $J_2$
contains $[b',b'+|M|]\subset[b',2b']$, on which the density is at least
$\tilde\omega(b')/(2b')$. Hence $\tilde\nu(M)\le4\tilde\nu(G)$. If
$\ell(M)>\log 2$ and $\tilde\omega\le\omega_*$ on $T$, then
$2\tilde\nu(M)\le2\omega_*\ell(M)\le-Q$ by \eqref{eq:squaregain}.
In the remaining case $\ell(T)\le\Lambda_0$, the
density $\tilde\omega(x)/x$ varies by a bounded factor on $T$, so
$\tilde\nu(M)\le C\,\tilde\nu(G)$.
\end{proof}

\section{The measure removed at successive levels}\label{sec:measure}

We prove Theorem~\ref{thm:allprofiles} across this section and the next two.
Throughout Sections~\ref{sec:measure}--\ref{sec:convergence}, constants
$C\ge1$ and $c>0$ depend only on $P$ and may change from line to line.

\begin{lemma}\label{lem:shrink}
The radii $r_n$ tend to $0$ as $n\to\infty$.
\end{lemma}

\begin{proof}
Suppose to the contrary that $r_n$ decreases to a positive limit $r_\infty>0$.
Since $0<a_{n+1}<r_{n+1}<d_n<a_n<r_n$, the sequences $r_n,a_n,d_n$ all converge
to $r_\infty$. The intervals composing $E_n$ have pairwise disjoint interiors
and lie in a fixed compact set bounded away from $0$, on which $\log|P'|$ in
the $x$-coordinate is uniformly Lipschitz. Thus the sum of the oscillations of
$\log|P'|$ over the pieces of $E_n$ is uniformly bounded. Changing coordinates
between $x$ and $y$ only at the initial and final steps shows that $H^{q_n-1}$
has uniformly bounded derivative distortion on $A_{1,n}$. Since
$I_{1,n}=H([0,a_n])$ has length bounded away from $0$, the average slope of
$H^{q_n-1}$ on $I_{1,n}$ is uniformly bounded, and therefore $H_n$ is uniformly
Lipschitz on $[0,a_n]$. This contradicts
$H_n(a_{n+1})-H_n(a_n)=d_n+a_{n+1}\to2r_\infty>0$ while $a_n-a_{n+1}\to0$.
\end{proof}

Put
\[
 \alpha_n=1-\frac{r_{n+1}}{r_n}\in(0,1),\qquad
 b_n=\log\frac{u_n}{r_{n+1}},\qquad
 x_n=\tilde\nu(E_n),\qquad
 \lambda_n=\tilde\nu(E_n\setminus E_{n+1}).
\]
Here $r_n,a_n,u_n$ are defined in the coordinate $y$, while $\ell$, $\tilde\nu$,
and $v$ are evaluated in $x$. By Lemma~\ref{lem:shrink},
$\sum_{n=0}^\infty\alpha_n=\infty$ and
\[
 \epsilon_n:=\sup\{\tilde\omega(|x|):|Y(x)|\le r_n\}\longrightarrow0
 \qquad\text{as }n\to\infty.
\]

The change in mass is exactly
\[
 x_{n+1}-x_n=\tilde\nu\bigl((-1)^n B_n\bigr)-\lambda_n.
\]
The new interval has mass at most $C\epsilon_n b_n$. We still have
to control $b_n$, which could in principle be large, and find a
lower bound on the losses. For both tasks we follow a gap backwards
through the cycle and estimate the change of cross ratio forwards.

\begin{lemma}[Following one gap along the cycle]\label{lem:gapfollow}
For $n\ge1$ let $T\subset A_n^+$ be a compact interval decomposed into adjacent intervals
$T=G\cup M\cup R$ with $M$ in the middle. For $1\le i\le q_n$ write
$T_i=F_i(T)$, $G_i=F_i(G)$, $M_i=F_i(M)$, $R_i=F_i(R)$ using the level-$n$
extended branches, and set $\operatorname{cr}_i=\operatorname{cr}(T_i,M_i)$.
Then either
\begin{equation}\label{eq:phase}
 \log\operatorname{cr}(T,M)\le C+C\sum_{i=1}^{q_n-1}\min\{1,\tilde\nu(G_i)\},
\end{equation}
or else $|M_i|\le|G_i|$ for all $1\le i<q_n$. In the second case, every
subinterval $M'\subset M$ adjacent to $G$ and every interval
$T'=G\cup M'\cup R'\subset A_n^+$ with $R'$ adjacent to $M'$ satisfies
\begin{equation}\label{eq:phasetwo}
 \log\operatorname{cr}(T',M')
 \le\log\operatorname{cr}(T'_1,M'_1)+C\sum_{i=1}^{q_n-1}\min\{1,\tilde\nu(G_i)\}.
\end{equation}
\end{lemma}

\begin{proof}
By property~(c) of Section~\ref{sec:extendedbranches}, each
$A_{i,n}^+$ with $1\le i<q_n$ lies in a single annulus
$r_{j+1}\le|y|\le r_j$ with $0\le j<n$. By Lemma~\ref{lem:shrink},
for all $j$ beyond a fixed threshold we have
$\tilde\omega\le\omega_*$ on that annulus, while for the finitely many
remaining $j$ the $\ell$-measure is bounded by a fixed $\Lambda_0$. Hence
Lemma~\ref{lem:step} applies with a single constant $C$ to every
subinterval of each $A_{i,n}^+$. Part~(a) bounds the increase of
the log cross ratio by $C$ at every step. Whenever $|M_i|\le|G_i|$,
part~(b) also bounds it by $C\tilde\nu(G_i)$. Taking the smaller
bound gives
\[
 \log\operatorname{cr}_{i+1}-\log\operatorname{cr}_i
 \le C\min\{1,\tilde\nu(G_i)\}.
\]

If $|M_i|>|G_i|$ for some $1\le i<q_n$, choose the largest such index $i$. Then
$\operatorname{cr}_i\le|G_i|/|M_i|<1$. The step from $i$ to $i+1$ increases the
log cross ratio by at most $C$. Summing the displayed bound over
the subsequent steps gives \eqref{eq:phase}. Otherwise
$|M'_i|\le|M_i|\le|G_i|$ for all $1\le i<q_n$. The same bound
then applies to the primed intervals at every step, since the gap
$G_i$ is unchanged. Summing gives \eqref{eq:phasetwo}.
\end{proof}

The second alternative lets us shorten $M$ while keeping the same
gap $G$. We will use this freedom when the critical value is too
close to the right endpoint of $M$ to give a useful right margin.

\begin{proposition}[A long side interval forces a loss]\label{prop:gain}
For all $n\ge0$,
\begin{equation}\label{eq:gain}
 b_n\le C(\alpha_n+\lambda_n).
\end{equation}
\end{proposition}

\begin{proof}
If $\alpha_n\le1/2$, then $b_n\le\log(r_n/r_{n+1})=-\log(1-\alpha_n)\le2\alpha_n$.
Assume therefore that $\alpha_n>1/2$, $b_n\ge\log 4$, and $n\ge1$ (adjusting
$C$ at the end for $n=0$). In units of $r_n$ the return is
$\widetilde H_n(y)=H_n(r_n y)/r_n$ on $[-1,1]$.
Put $\rho=r_{n+1}/r_n$, $a=a_n/r_n$, $a'=a_{n+1}/r_n$, and
$u=u_n/r_n$, so $0<a'<\rho<a<u<1$ and $\rho<1/2$.

In these units apply Lemma~\ref{lem:gapfollow} to $T=[-1,1]$ with $G=[-1,-\rho]$,
$M=[-\rho,\rho]$, and $R=[\rho,1]$. Up to endpoints, the pullbacks $G_i$
($1\le i<q_n$) are pairwise disjoint subsets of $E_n\setminus E_{n+1}$, so
$\sum_{i<q_n}\tilde\nu(G_i)\le\lambda_n$. The cross ratio in $y$ is
$(1-\rho)^2/(4\rho)$. In the first alternative \eqref{eq:phase} of
Lemma~\ref{lem:gapfollow}, we obtain
$b_n\le\log(1/\rho)\le C(1+\lambda_n)\le 2C(\alpha_n+\lambda_n)$.

In the second alternative, set $T'=[-1,a]=\widetilde H_n([0,1])$. Under the first step $P$
from $A_n$, $T'_1$ is the image of $0\le y\le1$, where $P$ is
$P(0)-r_n^2 y^2$.
If $a\ge2\rho$, take $M'=M=[-\rho,\rho]$ and $R'=[\rho,a]$. These correspond to
$\rho\le y\le u$ and $0\le y\le\rho$ respectively, so
\[
 \operatorname{cr}(T',M')\ge c\,\frac{(1-\rho)(a-\rho)}{2\rho(1+a)}\ge\frac{c}{8},\qquad
 \operatorname{cr}(T'_1,M'_1)=\frac{\rho^2(1-u^2)}{u^2-\rho^2}
 \le\frac{1}{e^{2b_n}-1}.
\]
If $a<2\rho$, take $M'=[-\rho,-a']$ and $R'=[-a',a]$, which correspond to
$a\le y\le u$ and $0\le y\le a$ since $\widetilde H_n(a)=-a'$. Then
\[
 \operatorname{cr}(T',M')\ge c\,\frac{(1-\rho)(a+a')}{(\rho-a')(1+a)}\ge\frac{c}{4},\qquad
 \operatorname{cr}(T'_1,M'_1)=\frac{a^2(1-u^2)}{u^2-a^2}
 \le\frac{1}{e^{2b_n}/4-1}.
\]
In either case, \eqref{eq:phasetwo} gives $2b_n\le C+C\lambda_n$. Since
$\alpha_n>1/2$, this proves \eqref{eq:gain}.
\end{proof}

\begin{proposition}[A sudden drop in the relative gap forces a loss]\label{prop:drop}
For all $n\ge0$,
\begin{equation}\label{eq:drop}
 \alpha_n\le C e^{C\lambda_n}\alpha_{n+1}.
\end{equation}
\end{proposition}

\begin{proof}
We may assume $\alpha_{n+1}\le1/2$. In the coordinate of $H_{n+1}$, take
$T=A_{n+1}^+=[-r_{n+1},r_n]$ with
\[
 G=[r_{n+1},r_n],\qquad M=[r_{n+2},r_{n+1}],\qquad R=[-r_{n+1},r_{n+2}].
\]
For $1\le i<q_{n+1}$, the pullback $G_i=F_i(G)$ equals
$A_{i,n+1}^+\setminus A_{i,n+1}$ up to an endpoint. By property~(b) of the
extended branch construction, these intervals have pairwise disjoint interiors,
and for $i\ne q_n$ they lie in $E_n\setminus E_{n+1}$. The exceptional
gap $G_{q_n}=[u_n,r_n]$ in level-$n$ coordinates lies in the central
parent $A_n$. Its contribution to the sum in either alternative of
Lemma~\ref{lem:gapfollow} is at most one. Thus
\[
 \sum_{i=1}^{q_{n+1}-1}\min\{1,\tilde\nu(G_i)\}
 \le 1+\sum_{\substack{1\le i<q_{n+1}\\i\ne q_n}}\tilde\nu(G_i)
 \le 1+\lambda_n.
\]

The cross ratio of $M$ in $T$ (in $y$-coordinates) is
\[
 \frac{(r_n-r_{n+1})(r_{n+1}+r_{n+2})}{(r_{n+1}-r_{n+2})(r_n+r_{n+1})}
 \ge\frac{\alpha_n}{2\alpha_{n+1}}.
\]
In the first alternative \eqref{eq:phase} of Lemma~\ref{lem:gapfollow}, this
directly gives \eqref{eq:drop}. At time $1$, since $H_{n+1}(r_{n+2})=r_{n+2}$
and $H_{n+1}(r_{n+1})=-r_{n+1}$, the interval $R$ corresponds to
$r_{n+2}\le y\le r_{n+1}$, while $M_1$ contains the image of
$0\le y\le r_{n+2}$. Therefore
\begin{equation}\label{eq:flatstart}
 \operatorname{cr}_1
 \le\frac{|R_1|}{|M_1|}
 \le\frac{r_{n+1}^2-r_{n+2}^2}{r_{n+2}^2}
 =(1-\alpha_{n+1})^{-2}-1\le 6\alpha_{n+1},
\end{equation}
using $\alpha_{n+1}\le1/2$. In the second alternative \eqref{eq:phasetwo} with
$M'=M$, this yields $\alpha_n\le Ce^{C\lambda_n}\alpha_{n+1}^2$, which is
stronger than \eqref{eq:drop}.
\end{proof}

\begin{proposition}[Measure loss over two levels]\label{prop:twolevels}
For all $n\ge0$,
\begin{equation}\label{eq:twolevels}
 \lambda_n+\lambda_{n+1}\ge c\sqrt{\alpha_n\alpha_{n+1}}\,\min(1,x_n).
\end{equation}
\end{proposition}

\begin{proof}
The two losses come from opposite ends of one extended interval.
We first estimate their combined mass on each pullback. We then
sum along the cycle, allowing for the distortion accumulated
between that pullback and the end of the cycle.

\smallskip
\noindent\emph{The two gaps.}
Take again $T=A_{n+1}^+$ in the coordinate of $H_{n+1}$, now partitioned into
\[
 J=[-r_{n+1},-r_{n+2}],\qquad M=[-r_{n+2},r_{n+1}],\qquad J'=[r_{n+1},r_n].
\]
For $1\le i\le q_{n+1}$ use the level-$(n+1)$ branches and write
\[
 T_i=F_i(T),\quad M_i=F_i(M),\quad J_i=F_i(J),\quad
 J'_i=F_i(J'),\quad \operatorname{cr}_i=\operatorname{cr}(T_i,M_i).
\]
The gap $J'$ is the extension beyond $A_{n+1}$, whereas $J$ is
removed from $A_{n+1}$ at the next subdivision. Using the lengths
in $y$ and then changing coordinates gives
\[
 \operatorname{cr}(T,M)\ge c\,
 \frac{(r_{n+1}-r_{n+2})(r_n-r_{n+1})}
      {(r_{n+1}+r_{n+2})(r_n+r_{n+1})}
 \ge c'\,\alpha_n\alpha_{n+1}.
\]
Set $v_i=v(A_{i,n+1}^+)$ and $s_i=\sum_{l=i}^{q_{n+1}-1}v_l$ for
$1\le i<q_{n+1}$ (with $s_{q_{n+1}}=0$). As in Lemma~\ref{lem:gapfollow},
property~(c) of Section~\ref{sec:extendedbranches} lets us apply
Lemma~\ref{lem:step}(a) uniformly. Summing from time $i+1$ to the end gives
\[
 \operatorname{cr}_{i+1}\ge c\,\alpha_n\alpha_{n+1}e^{-C s_{i+1}}.
\]
\emph{The mass of the two margins.}
We use the cross ratio at time $i+1$ to estimate the mass at time $i$.
The intervening step supplies the extra decay in
Lemma~\ref{lem:step}(a) when the middle interval is long.
We claim that for every $1\le i<q_{n+1}$,
\begin{equation}\label{eq:bothmargins}
 \tilde\nu(J_i)+\tilde\nu(J'_i)
 \ge c\,\min(1,\operatorname{cr}_{i+1})^{1/2}\,\tilde\nu(T_i).
\end{equation}
To prove \eqref{eq:bothmargins}, let $\chi=\min(1,\operatorname{cr}_{i+1})$.
In absolute value in $x$-coordinates, write $T_i=[a,d]$, $M_i=[b,b']$,
$h=\ell(M_i)$, $\sigma_1=(b-a)/b$, and $\sigma_2=(d-b')/d$. Since
$\tilde\omega(|x|)/|x|$ is nonincreasing, the left-hand side of
\eqref{eq:bothmargins} is at least
$\sigma_1\tilde\omega(b)+\sigma_2\tilde\omega(d)$. We may assume
$\tilde\nu(M_i)\ge\frac{1}{2}\tilde\nu(T_i)$, since otherwise
\eqref{eq:bothmargins} is immediate.

Suppose first that $h\le1$. Since $\tilde\omega(x)/x$ is
nonincreasing for $x>0$ and $b'\le eb$, we have
$\tilde\nu(M_i)\le(|M_i|/b)\tilde\omega(b)\le e\,\tilde\omega(b)$. If
$d>2b'$, then $\sigma_2\ge1/2$ and \eqref{eq:bothmargins} follows immediately
since $\tilde\omega(d)\ge\tilde\omega(b)$. Otherwise $d\le2eb$, so
\[
 \sigma_1+\sigma_2\ge2\sqrt{\sigma_1\sigma_2}
 =2\Bigl(\operatorname{cr}_i\frac{|M_i|\,|T_i|}{bd}\Bigr)^{1/2}
 \ge c\,\operatorname{cr}_i^{1/2}\,\frac{|M_i|}{b},
\]
which suffices because $\operatorname{cr}_i\ge c\operatorname{cr}_{i+1}$ by
Lemma~\ref{lem:step}(a).

Suppose now that $h>1$. Then $\tilde\nu(M_i)\le h\,\tilde\omega(b')$ and
$\tilde\omega(b)\ge e^{-h}\tilde\omega(b')$ (since $\tilde\omega(t)/t$ is
nonincreasing and $b'/b=e^h$). By the second bound in Lemma~\ref{lem:step}(a),
$\operatorname{cr}_i\ge c\,e^{3h/4}\chi$. Since $|M_i|\ge b'/2$, $|T_i|\ge d/2$,
and $b'/b=e^h$, we obtain
$\sigma_1\sigma_2=\operatorname{cr}_i|M_i|\,|T_i|/(bd)\ge c\,e^{7h/4}\chi$.
Therefore the left-hand side of \eqref{eq:bothmargins} is at least
\[
 \tilde\omega(b')(e^{-h}\sigma_1+\sigma_2)
 \ge 2\tilde\omega(b')e^{-h/2}\sqrt{\sigma_1\sigma_2}
 \ge c\,\tilde\omega(b')e^{3h/8}\chi^{1/2}
 \ge c\,\chi^{1/2}\tilde\nu(M_i),
\]
proving \eqref{eq:bothmargins}.

\emph{Summing over the old pieces.}
We omit $i=q_n$ because the corresponding extended interval
$B_n^+$ belongs to the central parent $A_n$. The remaining extended
intervals tile $E_n$. For $i\ne q_n$, the intervals $J_i$ are pairwise interior-disjoint subsets of
$E_{n+1}\setminus E_{n+2}$ up to endpoints, since $J$ is the
left gap in the level-$(n+1)$ central interval and pulls back by
the unextended branches. The $J'_i$ are the extensions beyond
$A_{i,n+1}$, hence are pairwise interior-disjoint subsets of
$E_n\setminus E_{n+1}$ up to endpoints by the tiling of
Section~\ref{sec:geometry}. Summing \eqref{eq:bothmargins} over
$1\le i<q_{n+1}$, $i\ne q_n$, yields
\[
 \lambda_n+\lambda_{n+1}
 \ge c\sqrt{\alpha_n\alpha_{n+1}}
 \sum_{\substack{1\le i<q_{n+1}\\i\ne q_n}}
 \tilde\nu(A_{i,n+1}^+)\,e^{-C s_{i+1}}.
\]
To estimate the sum, put $w_i=\tilde\nu(A_{i,n+1}^+)$ for $i\ne q_n$
and $w_{q_n}=0$. Let $S_i=\sum_{l=i}^{q_{n+1}-1}w_l$.
Then $S_1=x_n$ by the tiling, and $S_{q_{n+1}}=0$.
Since $v_l\le2w_l$ except at the omitted index, where
$v_{q_n}\le\sup\tilde\omega$, we have
$s_{i+1}\le 2S_{i+1}+\sup\tilde\omega$.
The sum in the last display is therefore bounded below by
\[
 c\sum_{i=1}^{q_{n+1}-1} w_i e^{-2C S_{i+1}}
 \ \ge\ c\sum_{i=1}^{q_{n+1}-1}
       \int_{S_{i+1}}^{S_i} e^{-2Ct}\,dt
 =c\int_0^{x_n}e^{-2Ct}\,dt
 \ \ge\ c'\min(1,x_n).
\]
Here the integrand is decreasing and each interval has length $w_i$.
This proves \eqref{eq:twolevels}.
\end{proof}

\begin{theorem}\label{thm:measurezero}
The distortion measure of the noncentral pieces satisfies $x_n\to0$ as
$n\to\infty$.
\end{theorem}

\begin{proof}
If $\lambda_n\le1$, then Proposition~\ref{prop:drop} gives
$\alpha_{n+1}\ge c\,\alpha_n$, while if $\lambda_n>1$, then
$\lambda_n\ge\alpha_n$. Combining with Proposition~\ref{prop:twolevels} yields,
for a constant $c_1\in(0,1]$,
\[
 \lambda_n+\lambda_{n+1}\ge c_1\alpha_n\min(1,x_n)\qquad\text{for all }n\ge0.
\]
The intervals of $E_{n+1}$ are the children in $E_n$ together with
$A_{q_n,n+1}=(-1)^n[r_{n+1},u_n]$. The latter has $\ell$-measure at most $Cb_n$ by
the bi-Lipschitz change of coordinates, so
$\tilde\nu(A_{q_n,n+1})\le C\epsilon_n b_n$. Since $\epsilon_n\to0$,
Proposition~\ref{prop:gain} gives, for all sufficiently large $n$,
\[
 x_{n+1}=x_n-\lambda_n+\tilde\nu(A_{q_n,n+1})
 \le x_n-\tfrac{1}{2}\lambda_n+C\epsilon_n\alpha_n.
\]

The loss estimate involves two consecutive levels, whereas the
last inequality uses only one. Split the coefficient $1/2$ equally
between the two levels by setting $z_n=x_n-\lambda_n/4$.
Since $0\le\lambda_n\le x_n$, we have $3x_n/4\le z_n\le x_n$ and
\[
 \begin{aligned}
 z_{n+1}-z_n
 &\le -\tfrac14(\lambda_n+\lambda_{n+1})+C\epsilon_n\alpha_n\\
 &\le \alpha_n\bigl(C\epsilon_n-\tfrac{c_1}{4}\min(1,z_n)\bigr).
 \end{aligned}
\]
Fix $0<\delta<1$. For all sufficiently large $n$ we have
$C\epsilon_n\le c_1\delta/8$. Whenever $z_n\ge\delta$, the sequence
then decreases by at least $c_1\delta\alpha_n/8$. Since
$\sum_n\alpha_n=\infty$ and $z_n\ge0$, it must eventually fall below
$\delta$. From below $\delta$ a single step can increase it by at
most $C\epsilon_n\alpha_n\le\delta$, so it stays below $2\delta$
thereafter. Thus $z_n\to0$, and the comparison gives $x_n\to0$.
\end{proof}

\section{Real bounds}\label{sec:realbounds}

\begin{proposition}\label{prop:realbounds}
The radii $r_n$ satisfy the real a priori bounds \eqref{eq:ratios}:
\[
 0<\inf_n\frac{r_{n+1}}{r_n}\le\sup_n\frac{r_{n+1}}{r_n}<1.
\]
\end{proposition}

\begin{proof}
We bound the ratios away from $1$ and away from $0$ in two steps.

\emph{Step 1. Ratios bounded away from $1$.}
By Lemma~\ref{lem:step}(a) and Theorem~\ref{thm:measurezero}, all steps from
time $1$ to $q_{n+1}$ together increase the logarithm of a cross ratio in
$A_{n+1}^+$ by at most
\begin{equation}\label{eq:totalcost}
 C\sum_{i=1}^{q_{n+1}-1}v(A_{i,n+1}^+)
 \le C(x_n+\epsilon_n)\le C,
\end{equation}
using $v\le2\tilde\nu$ for $i\ne q_n$ and $v\le\epsilon_n$ for $i=q_n$.
Applying this bound to the interval configuration of
Proposition~\ref{prop:drop} together with \eqref{eq:flatstart} gives, whenever
$\alpha_{n+1}\le1/2$,
\[
 \frac{\alpha_n}{2\alpha_{n+1}}\le C\alpha_{n+1},
\]
so $\alpha_{n+1}\ge\min(1/2,c\sqrt{\alpha_n})$.
By induction $\alpha_n\ge\min(\alpha_0,1/2,c^2)>0$, and hence
$\sup_n r_{n+1}/r_n<1$.

\emph{Step 2. Ratios bounded away from $0$.}
As in Proposition~\ref{prop:gain}, use the rescaled return
$\widetilde H_n(y)=H_n(r_n y)/r_n$, with
$\rho=r_{n+1}/r_n$, $a=a_n/r_n$, and $u=u_n/r_n$. Assume $n$ is large and
$\rho<1/8$. Since $\lambda_n\le x_n\le C$, Proposition~\ref{prop:gain} gives
$u\le C\rho$. Let $g\in(u,1)$ be the unique point with $\widetilde H_n(g)=-1/2$. We claim
that $g\ge c$. Here is why this is the missing estimate.
The first iterate sends the interval $[0,u]$ to an interval of
length $r_n^2 u^2$. If $g$ stays away from zero, the fraction
of the image of $[0,g]$ occupied by this interval is $O(\rho^2)$.
At the return, the corresponding fraction is at least of order
$\rho$. We will compare these fractions by a cross ratio.

\smallskip
\noindent\emph{A lower bound for $g$.}
Suppose $g\le1/4$ and put $K(y)=H_{n-1}(r_n y)/r_n$.
Then $\widetilde H_n=-K^2$ on $[0,1]$ and $K(1)=1$. Because $K^2(u)=\rho<u$ and
$K^2(g)=1/2>g$, there exists $p\in(u,g)$ with $K^2(p)=p$. Set $p'=K(p)$ and
$g'=K(g)$. Since $K$ is strictly decreasing on $(0,r_{n-1}/r_n]$ with
$K(1)=1$, we have $1<g'<p'$ and $K$ maps $T=[p,p']$ onto itself, exchanging the
endpoints. Moreover, $K^2$ maps $M=[g,g']$ onto $[1/2,g'']$ with
$g''=K(1/2)\in(1,g')$, while mapping $[p,g]$ onto $[p,1/2]$ and $[g',p']$ onto
$[g'',p']$. Thus under $K^2$, the middle interval $M$ shrinks while both
margins grow, so in these rescaled $y$-coordinates
$\operatorname{cr}(T,M)$ increases by at least the factor
\[
 \frac{1/2-p}{g-p}\ge\frac{1}{2g}.
\]
On the other hand, in level-$(n-1)$ coordinates $K^2$ consists of
two passages through $r_n T\subset A_{n-1}$
and through subintervals of $A_{l,n-1}$ ($1\le l<q_{n-1}$). For large $n$ we
have $\tilde\omega\le\omega_*$ on $A_{n-1}$, so Lemma~\ref{lem:step}(a) applies
to every step (including the two steps from $r_n T$). Counting the bi-Lipschitz
change of coordinates at the ends, the logarithm of the cross-ratio increase is
at most $C(1+\epsilon_{n-1}+x_{n-1})\le C$. Hence $1/(2g)\le e^C$, proving
$g\ge c$.

\emph{Comparison with the first iterate.}
Finally, take $T=[-1,a]=\widetilde H_n([0,1])$ and $M=[-1/2,-\rho]$. Its margins are
$[-1,-1/2]$ and $[-\rho,a]$, so $\operatorname{cr}(T,M)\ge c\rho$. At time $1$,
under $y\mapsto P(0)-r_n^2 y^2$, the cross ratio is
\[
 \operatorname{cr}(T_1,M_1)=\frac{u^2(1-g^2)}{g^2-u^2}.
\]
If $u\ge g/2$, then $\rho\ge c$ since $u\le C\rho$ and $g\ge c$. Otherwise
$u<g/2$, so $\operatorname{cr}(T_1,M_1)\le 2u^2/g^2\le C\rho^2$. By
\eqref{eq:totalcost} at level $n$, the remaining steps up to time $q_n$
increase the cross ratio by at most a bounded factor, yielding
$c\rho\le C\rho^2$ and hence $\rho\ge c$. Since the finitely many initial
ratios lie in $(0,1)$, this establishes \eqref{eq:ratios}.
\end{proof}

\begin{proposition}\label{prop:margins}
The following uniform geometric estimates hold for all $n\ge0$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $r_n-u_n\ge c\,r_n$, and the inverse branches of $P^{q_n-i}$
($1\le i<q_n$) have uniformly bounded derivative distortion on the orbit hull
$Y^{-1}(I_{q_n,n})$.
\item There exists $\theta\in(0,1)$ such that for every $n\ge0$ and every
$1\le i\le q_n$, the level-$(n+1)$ children contained in $A_{i,n}$ occupy at
most a fraction $\theta$ of the Euclidean length of $Y^{-1}(A_{i,n})$, and for
$1\le i<q_n$ at most a fraction $\theta$ of its $\ell$-measure.
\item $\sup_n\ell(E_n)<\infty$, and for all $0\le k\le n$,
\begin{equation}\label{eq:oldmass}
 \sum_{\substack{1\le i<q_n\\q_{n-k}\nmid i}}\ell(A_{i,n})
 \le C\theta^k.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For an interval $D$ in the actual $y$-coordinate write
$\widehat D=Y^{-1}(D)$ and put $\widehat F_i=Y^{-1}F_iY$.
By \eqref{eq:totalcost}, every $\widehat F_i$ has cross-ratio
defect bounded by a common constant $D_0$ on $\widehat A_n^+$.

\emph{Part~(a).} For $n\ge1$, take
\[
 T=(-1)^n[-r_n,r_{n-1}],\qquad M=(-1)^n[-r_{n+1},r_n],\qquad
 L=(-1)^n[-r_n,-r_{n+1}].
\]
The two margins of $M$ in $T$ have lengths $r_n-r_{n+1}$ and
$r_{n-1}-r_n$. Thus $\operatorname{cr}(\widehat T,\widehat M)\ge c$
by Proposition~\ref{prop:realbounds} and the bi-Lipschitz bounds on $Y$.
Since $H_n([u_n,r_n])=[-r_n,-r_{n+1}]$ and
$H_n([0,u_n])=[-r_{n+1},a_n]$, Section~\ref{sec:extendedbranches} gives
\[
 \widehat F_1(\widehat L)=[P(0)-r_n^2,P(0)-u_n^2],\qquad
 \widehat F_1(\widehat M)\supset[P(0)-u_n^2,P(0)].
\]
Using the defect bound on $\widehat T$ we obtain
\[
 c e^{-D_0}\le\operatorname{cr}(\widehat F_1(\widehat T),\widehat F_1(\widehat M))
 \le\frac{|\widehat F_1(\widehat L)|}{|\widehat F_1(\widehat M)|}
 \le\frac{r_n^2-u_n^2}{u_n^2},
\]
which gives $r_n-u_n\ge c\,r_n$ (decreasing $c$ to cover $n=0$).
The union $M_n=(-1)^n[-r_{n+1},u_n]$ of the two enlarged children
therefore has both margins at least $c\,r_n$ inside $A_n$.
The bi-Lipschitz bounds on $Y$ give a uniform lower bound on
the relative sizes of both margins of $\widehat M_n$ in $\widehat A_n$.
Since $\widehat I_{q_n,n}\subset\widehat M_n$, Lemma~\ref{lem:cross}(c)
on $\widehat A_n$ gives uniformly bounded derivative distortion
for every $\widehat F_i$ on the orbit hull. Conjugating by $Y$
gives the same conclusion for $F_i$ in the $y$-coordinate.

\emph{Part~(b).} For $n=0$ use just the identity on $A_0$.
By part~(a) each margin of $\widehat M_n$ in $\widehat A_n$ is at least a fraction
$c_*>0$ of $|\widehat A_n|$, so
$\operatorname{cr}(\widehat A_n,\widehat M_n)\ge c_*^2$.
Write $t_i=|\widehat F_i(\widehat M_n)|/|\widehat A_{i,n}|$
for the fraction occupied by the two children. By the arithmetic-geometric
mean inequality on the two pulled-back margins and the defect bound,
\[
 \frac{(1-t_i)^2}{4t_i}
 \ge\operatorname{cr}\bigl(\widehat A_{i,n},\widehat F_i(\widehat M_n)\bigr)
 \ge e^{-D_0}c_*^2.
\]
Consequently $t_i\le\theta_0$ for a uniform
$\theta_0\in(0,1)$. For $1\le i<q_n$, $A_{i,n}$ lies in a single annulus
$r_{j+1}\le|y|\le r_j$, on which the density $1/|x|$ of $d\ell$ varies by a
bounded factor by \eqref{eq:ratios}. Hence the children in $A_{i,n}$ also
occupy at most a fixed fraction $\theta\in[\theta_0,1)$ of $\ell(A_{i,n})$.

\emph{Part~(c).} Since $\ell(A_{q_n,n+1})\le C\log(r_n/r_{n+1})\le C$, part~(b) gives
$\ell(E_{n+1})\le\theta\,\ell(E_n)+C$, whence $\sup_n\ell(E_n)<\infty$. For
$0\le k\le n$, the noncentral intervals $A_{i,n}$ with $q_{n-k}\nmid i$ are
precisely the level-$n$ descendants of $E_{n-k}$ (since descendants of
$A_{n-k}$ have indices divisible by $q_{n-k}$). Iterating part~(b) $k$ times
gives \eqref{eq:oldmass}.
\end{proof}

As a direct consequence of Propositions~\ref{prop:realbounds}
and~\ref{prop:margins}, the cross-ratio defects of the extended inverse
branches vanish asymptotically.

\begin{corollary}\label{cor:defect}
In the original coordinate, write $\widehat F_i=Y^{-1}F_i Y$ on
$\widehat A_n^+=Y^{-1}(A_n^+)$, using the actual signs of the intervals. For
all $0\le k\le n-1$,
\[
 \max_{1\le i<q_n}\operatorname{def}(\widehat F_i,\widehat A_n^+)
 \le C\bigl(\theta^k+\omega(C r_{n-1-k})\bigr).
\]
In particular, the defects tend uniformly to $0$ as $n\to\infty$, and if $P''$
is H\"older continuous at $0$ they decay exponentially.
\end{corollary}

\begin{proof}
On each noncentral extended piece, the inverse of $P$ is the inverse of the
outside factor followed by a signed square root. By Lemma~\ref{lem:cross}(a,b),
its defect is bounded by twice the oscillation of $\log|P'(x)/x|$ on the piece.
By disjointness and the tiling $\bigcup_{i<q_n}A_{i,n}^+=E_{n-1}\cup B_{n-1}^+$
from Section~\ref{sec:geometry}, summing over all steps gives
\[
 \operatorname{def}(\widehat F_i,\widehat A_n^+)
 \le 2\int_{Y^{-1}(E_{n-1}\cup B_{n-1}^+)}\omega(|x|)\,d\ell(x).
\]
This domain has uniformly bounded $\ell$-measure by
Propositions~\ref{prop:realbounds} and~\ref{prop:margins}. Outside $A_{n-1-k}$
only descendants of $E_{n-1-k}$ appear, whose total $\ell$-measure is at most
$C\theta^k$ by \eqref{eq:oldmass} at level $n-1$. Inside $A_{n-1-k}$ we have
$|x|\le C r_{n-1-k}$. This gives the bound. Taking $k=\lfloor(n-1)/2\rfloor$
yields convergence to $0$, and if $P''(x)-P''(0)=O(|x|^\beta)$ then integrating
once gives $\omega(t)=O(t^\beta)$, which decays exponentially since $r_m$
decreases at least geometrically by \eqref{eq:ratios}.
\end{proof}

\begin{remark}
Corollary~\ref{cor:defect} bounds the possible decrease of cross ratios, but in
the general $C^2$ class it implies no rate of convergence of the
renormalizations (consistent with \cite[Theorem~1.2]{CMMT09}).
\end{remark}

\section{Convergence in the original coordinates}\label{sec:convergence}

\subsection{Compactness of normalized branches}
Since $Y$ need not be $C^2$, we prove $C^2$ precompactness directly in the
original coordinate $x$ on the orbit intervals in the original $C^2$
domain of $P$. Derivatives at the endpoints of that domain are one-sided.
Write $X_{i,n}=Y^{-1}(I_{i,n})$, $X_n=X_{q_n,n}$,
and $F_{i,n}\colon X_n\to X_{i,n}$ for the inverse of $P^{q_n-i}$ on $X_{i,n}$.

\begin{proposition}\label{prop:compactness}
Normalize the source $X_n$ and target $X_{i,n}$ of each inverse branch
$F_{i,n}$ ($1\le i<q_n$, $n\ge1$) increasingly to $[0,1]$ by affine maps. The
resulting family of diffeomorphisms of $[0,1]$, together with their inverses,
is precompact in $C^2([0,1])$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:margins}(a), the normalized inverse branches have
absolute first derivatives bounded above and away from $0$. For a given branch
$F_{i,n}$, write $x=\min X_n+|X_n|z$ with $z\in[0,1]$. Differentiating
$\log|F_{i,n}'(x)|=-\sum_{j=i}^{q_n-1}\log|P'(F_{j,n}(x))|$ with respect to
$z$ gives the logarithmic derivative of the normalized branch
\[
 L_{i,n}(z):=-\sum_{j=i}^{q_n-1}
 \frac{P''(F_{j,n}(x))}{P'(F_{j,n}(x))}\,|X_n|F_{j,n}'(x).
\]
On the original domain of $P$, $|P''(u)/P'(u)|\le C/|u|$. Moreover,
$|X_n|\,|F_{j,n}'(x)|\le C|X_{j,n}|\le C|Y^{-1}(A_{j,n})|$, and on each
$Y^{-1}(A_{j,n})$ the ratio of maximum to minimum $|u|$ is bounded by
\eqref{eq:ratios}. Hence the $j$-th summand has modulus at most
$C\ell(A_{j,n})$. Since $\sup_n\ell(E_n)<\infty$ by
Proposition~\ref{prop:margins}(c), the functions $L_{i,n}$ are uniformly
bounded, and therefore the normalized branches are uniformly bounded in
$C^2([0,1])$.

We now show that the family $\{L_{i,n}\}$ is equicontinuous on $[0,1]$. Fix an
integer $k\ge1$ and consider $n>k$. By \eqref{eq:oldmass}, the tail sum over
all indices $j\in\{i,\dots,q_n-1\}$ with $q_{n-k}\nmid j$ has supremum norm at
most $C\theta^k$, which can be made arbitrarily small by choosing $k$ large. It
therefore suffices to show equicontinuity for fixed $k$ of the finite sum over
the fewer than $2^k$ indices $j$ divisible by $q_{n-k}$.

For each retained $j$, the interval $A_{j,n}$ lies inside $A_{n-k}$
and outside $\operatorname{int}(A_n)$. Hence
$r_n\le |Y(F_{j,n}(x))|\le r_{n-k}$. Let $L$ be a bi-Lipschitz
constant for $Y$ and put $\rho=\inf_p r_{p+1}/r_p>0$ by
\eqref{eq:ratios}. Since $r_{n+1}<a_n<r_n$ by \eqref{eq:ordering},
the rescaled coordinate $u=F_{j,n}(x)/a_n$ satisfies
\[
 \frac{1}{L}\le\frac{r_n}{L a_n}\le |u|
 \le L\frac{r_{n-k}}{a_n}\le L\rho^{-(k+1)}.
\]
Let $K_k$ be the compact set of real $u$ satisfying these outer bounds.

Since $a_n\to0$, choose $N(k)>k$ so that $a_n K_k$ lies in the
interior of the original $C^2$ domain of $P$ for every $n\ge N(k)$.
The finitely many functions $L_{i,n}$ with $n<N(k)$ are continuous
on $[0,1]$ and hence form an equicontinuous family. We treat the
remaining levels on $K_k$, where $P'(a_n u)\ne0$.

Write $u_{j,n}(z)=F_{j,n}(x)/a_n$. The $j$-th summand is
$-\beta_n(u_{j,n}(z))\,u_{j,n}'(z)$, where
\[
 \beta_n(u)=\frac{a_n P''(a_n u)}{P'(a_n u)}
 =\frac{P''(a_n u)}{P'(a_n u)/(a_n u)}\cdot\frac{1}{u}
 \longrightarrow\frac{1}{u}
 \qquad\text{uniformly on }K_k.
\]
Indeed, both $P''(a_n u)$ and $P'(a_n u)/(a_n u)$ tend uniformly to
$P''(0)<0$. Thus the continuous functions $\beta_n$ are uniformly bounded
and equicontinuous on $K_k$. The maps $u_{j,n}$ have uniformly bounded
$C^2([0,1])$ norms for fixed $k$, since their ranges lie in $K_k$,
$|X_{j,n}|/a_n\le\operatorname{diam} K_k$, and the affinely normalized
branches already have a uniform $C^2$ bound. This proves equicontinuity
of the retained summands and hence of their sums for fixed $k$.
The uniform tail estimate now gives equicontinuity of the full family
$\{L_{i,n}\}$. By Arzel\`a--Ascoli, the normalized inverse branches are
precompact in $C^2([0,1])$, and since their first derivatives are uniformly
bounded away from $0$, the same holds for their inverses.
\end{proof}

\subsection{Bi-infinite limit orbits}
For each $n\ge0$, let $D_n=(-1)^n h_n^{-1}Y^{-1}([-a_n,a_n])$ be the varying
domain corresponding to $[-a_n,a_n]$ in the coordinates of $f_n$. Note that
$\max D_n=1$ (since $Y((-1)^n h_n)=(-1)^n a_n$), and because $Y$ is
differentiable at $0$ with $Y'(0)>0$, we have $\min D_n\to-1$ as $n\to\infty$.

\begin{proposition}\label{prop:limits}
Every sequence $n_j\to\infty$ has a subsequence along which, for every
$i\in\Z$, $k_{n_j+i}\to\kappa_i$ and $f_{n_j+i}\to g_i$ in $C^2$ on the
varying domains $D_{n_j+i}$ (after affine identification with $J=[-1,1]$).
Moreover, there exist constants $0<\kappa_{\min}\le\kappa_{\max}<1$,
$T_0=1+\eta>1$, $M>0$, and $m_0>0$ (depending only on $P$) such that every such
bi-infinite limit sequence $\{g_i\}_{i\in\Z}$ has the following properties.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\kappa_i\in[\kappa_{\min},\kappa_{\max}]$ for all $i\in\Z$, and $g_i$
extends to an even $C^2$ unimodal map $g_i(x)=\Phi_i(x^2)$ on $[-T_0,T_0]$ with
$g_i(0)=1$, $g_i(1)=-\kappa_i$, and $f_{n_j+i}\to g_i$ in $C^2([-T_0,T_0])$.
\item Each $\Phi_i\colon[0,T_0^2]\to[g_i(T_0),1]$ is a decreasing $C^2$
diffeomorphism with $\|\Phi_i\|_{C^2([0,T_0^2])}\le M$ and
$|\Phi_i'(t)|\ge m_0$ for all $t\in[0,T_0^2]$.
\item For every $i\in\Z$, $g_i$ maps $[-\kappa_i,\kappa_i]$ disjointly to its
right and satisfies the period-doubling renormalization identity
\begin{equation}\label{eq:limitrenorm}
 g_{i+1}(x)=-\frac{1}{\kappa_i}\,g_i\bigl(g_i(-\kappa_i x)\bigr)
 \qquad\text{for all }x\in[-T_0,T_0].
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
By \eqref{eq:ordering} and Proposition~\ref{prop:margins}(a),
$a_{i+1}<u_{i+1}\le(1-c)r_{i+1}<(1-c)a_i$, while
$a_{i+1}>r_{i+2}$ and $a_i<r_i$ give
$a_{i+1}/a_i>r_{i+2}/r_i\ge c^2$ by \eqref{eq:ratios}. Since
$a_i=|Y((-1)^i h_i)|$ and $Y$ is differentiable at $0$ with $Y'(0)>0$, there
exist $0<\kappa_{\min}\le\kappa_{\max}<1$ such that
$k_i=h_{i+1}/h_i\in[\kappa_{\min},\kappa_{\max}]$ for all sufficiently large
$i$.

\emph{The first step and the remaining iterates.}
On $D_n$ separate the first step from the rest of the return.
Measure the drop from the critical value in units of $a_n^2$ by setting
\[
 Q_n(x)=\frac{P(0)-P((-1)^n h_n x)}{a_n^2},\qquad
 \Phi_n^{\mathrm{ret}}(t)=\frac{(-1)^n}{h_n}
    P^{q_n-1}\bigl(P(0)-a_n^2t\bigr)\quad(0\le t\le1).
\]
Then $Q_n(D_n)=[0,1]$ and $f_n=\Phi_n^{\mathrm{ret}}\circ Q_n$ on $D_n$.
Since $a_n^2=P(0)-P((-1)^nh_n)\sim-P''(0)h_n^2/2$, Taylor's
formula and continuity of $P''$ give
\[
 Q_n(x)\longrightarrow x^2\quad\text{in }C^2
 \text{ on every fixed bounded interval.}
\]
For $n\ge1$, the interval $[P(0)-a_n^2,P(0)]$ is exactly $X_{1,n}$.
On this interval $P^{q_n-1}=F_{1,n}^{-1}$, so $\Phi_n^{\mathrm{ret}}$
is the forward branch of Proposition~\ref{prop:compactness} in affine
coordinates. Its endpoint values are $1$ and $-k_n$, and the target
length $1+k_n$ is bounded above and away from zero. Thus these maps
are precompact in $C^2([0,1])$, with absolute derivatives bounded
away from zero.

Given $n_j\to\infty$, diagonal extraction yields a subsequence
along which, for every $i\in\Z$,
\[
 k_{n_j+i}\to\kappa_i,\qquad
 \Phi_{n_j+i}^{\mathrm{ret}}\to\Phi_i\quad\text{in } C^2([0,1]).
\]
The affine identifications of $J$ with $D_{n_j+i}$ tend to the
identity. Composing with $Q_{n_j+i}$ therefore gives the stated
$C^2$ convergence on the varying domains to
\[
 g_i(x)=\Phi_i(x^2),\qquad g_i(0)=1,\qquad g_i(1)=-\kappa_i.
\]
Here $\Phi_i\colon[0,1]\to[-\kappa_i,1]$ is a decreasing $C^2$ diffeomorphism
with $\|\Phi_i\|_{C^2([0,1])}\le M_1$ and $|\Phi_i'|\ge m_1>0$ uniformly in
$i\in\Z$, with $M_1,m_1$ depending only on $P$.

\emph{Passing the identity to the limit.}
For every $n$, the exact renormalization identity
\begin{equation}\label{eq:renorm}
 f_{n+1}(x)=-\frac{1}{k_n}\,f_n\bigl(f_n(-k_n x)\bigr)
\end{equation}
holds whenever both arguments lie in the domain of $f_n$. As $x$ runs over
$D_{n+1}$, the two arguments of $f_n$ in \eqref{eq:renorm} correspond in the
level-$n$ symmetric coordinate to $[-a_{n+1},a_{n+1}]$ and $[d_n,a_n]$, both
contained in $[-a_n,a_n]$. Thus we can pass to the limit in
\eqref{eq:renorm} on the varying domains to obtain
\eqref{eq:limitrenorm} on $J$.

To see that the two intervals remain strictly separated, observe that
by \eqref{eq:ordering} and Proposition~\ref{prop:margins}(a),
\[
 d_n-a_{n+1}>r_{n+1}-u_{n+1}\ge c\,r_{n+1}\ge c\,a_{n+1}.
\]
The point $-k_n$ corresponds to $-a_{n+1}$ in the level-$n$
symmetric coordinate, and $H_n(-a_{n+1})=d_n$. These points lie on
opposite sides of zero. Since $Y^{-1}(y)=y/Y'(0)+o(|y|)$ from
both sides, we have
\[
 \frac{f_n(-k_n)}{k_n}
 =\frac{|Y^{-1}((-1)^n d_n)|}
       {|Y^{-1}((-1)^{n+1}a_{n+1})|}
 =\frac{d_n}{a_{n+1}}\bigl(1+o(1)\bigr).
\]
Letting $n=n_j+i\to\infty$ and using evenness of $g_i$ gives
\[
 g_i(\kappa_i)=g_i(-\kappa_i)\ge(1+c)\kappa_i
 \ge\kappa_i+c\,\kappa_{\min}.
\]
Thus $g_i$ maps $[-\kappa_i,\kappa_i]$ strictly to its right with
a uniform gap $c_0=c\,\kappa_{\min}>0$.

\emph{Extending across the endpoints.}
The advantage of having a predecessor for every limit map is that
the renormalization identity defines the next map on a slightly
larger interval. To do this uniformly, choose
$T_0=1+\eta>1$ (depending only on $\kappa_{\min},\kappa_{\max},M_1$) so small
that $\kappa_{\max}T_0<1$ and $M_1\kappa_{\max}^2(T_0^2-1)\le\kappa_{\min}/2$.
For any $i\in\Z$ and $t\in[0,T_0^2]$, we have $\kappa_i^2 t\in[0,1)$ and
\[
 \Phi_i(\kappa_i^2 t)
 \ge\Phi_i(\kappa_i^2)-M_1\kappa_i^2(T_0^2-1)
 =g_i(\kappa_i)-M_1\kappa_i^2(T_0^2-1)
 \ge\frac{\kappa_{\min}}{2}>0,
\]
so $\Phi_i(\kappa_i^2 t)^2\in[\kappa_{\min}^2/4,1]\subset(0,1]$. Therefore
\[
 \Phi_{i+1}(t):=-\frac{1}{\kappa_i}\,\Phi_i\bigl(\Phi_i(\kappa_i^2 t)^2\bigr)
\]
extends $\Phi_{i+1}$ from $[0,1]$ to $[0,T_0^2]$ as a decreasing $C^2$
diffeomorphism, since
\[
 \Phi_{i+1}'(t)
 =-2\kappa_i\,\Phi_i'\bigl(\Phi_i(\kappa_i^2 t)^2\bigr)\,
  \Phi_i(\kappa_i^2 t)\,\Phi_i'(\kappa_i^2 t)<0,
\]
with uniform bounds $\|\Phi_{i+1}\|_{C^2([0,T_0^2])}\le M$ and
$|\Phi_{i+1}'|\ge m_0>0$. Because $f_{n_j+i-1}\to g_{i-1}$ in $C^2$ on
$D_{n_j+i-1}$ with $D_{n_j+i-1}\to[-1,1]$, for large $j$ the set
$-k_{n_j+i-1}[-T_0,T_0]$ lies strictly inside $D_{n_j+i-1}$ and its image under
$f_{n_j+i-1}$ lies in $[\kappa_{\min}/4,1]\subset D_{n_j+i-1}$.
Here $1$ is the right endpoint, attained at $0$. The exact upper bound
follows from $f_n(D_n)=[-k_n,1]$. After affine identification
with $J$, convergence of the derivatives is uniform up to that endpoint,
so \eqref{eq:renorm} and the chain rule give $f_{n_j+i}\to g_i$ in
$C^2([-T_0,T_0])$.
\end{proof}

\subsection{Membership in the Epstein class}
For a nondegenerate real interval $U\subset\R$, write
$\C_U=(\C\setminus\R)\cup\operatorname{int}(U)$ for the complex plane slit along
$\R\setminus\operatorname{int}(U)$. We use the following precise
form of the Epstein property for the limits on $J$.

\begin{proposition}\label{prop:epstein}
There exists $\delta>0$, depending only on $P$, such that for every bi-infinite
limit sequence $\{g_i\}_{i\in\Z}$ as in Proposition~\ref{prop:limits} and every
$i\in\Z$, the inverse outside factor $\Phi_i^{-1}\colon[-\kappa_i,1]\to[0,1]$
extends to a real-symmetric univalent map
$\Phi_i^{-1}\colon\C_{(-\kappa_i-\delta,1+\delta)}\to\C$.
\end{proposition}

\begin{proof}
Fix a limit sequence from Proposition~\ref{prop:limits}, a subsequence
$n_j$ realizing it, and an index $i\in\Z$. For each $m\ge1$ put
$G=g_{i-m}=\Phi\circ Q$ on $[-T_0,T_0]$, where $\Phi=\Phi_{i-m}$ and
$Q(x)=x^2$. By Proposition~\ref{prop:limits}(b), the inverse
$\Phi^{-1}\colon[G(T_0),1]\to[0,T_0^2]$ is $C^2$ with uniformly bounded
nonlinearity
\[
 \sup_{y\in[G(T_0),1]}\left|\frac{(\Phi^{-1})''(y)}{(\Phi^{-1})'(y)}\right|\le B,
\]
where $B$ depends only on $P$. Set
$s_m=\prod_{r=1}^m(-\kappa_{i-r})$, so $|s_m|\le\kappa_{\max}^m$. Iterating
\eqref{eq:limitrenorm} $m$ times gives
\begin{equation}\label{eq:gm}
 \Phi_i(t)=s_m^{-1}G^{2^m-1}\bigl(\Phi(s_m^2 t)\bigr)\qquad\text{for }t\in[0,1].
\end{equation}

There are two limits. In Steps~1 and~2 we fix $m$ and let $j\to\infty$
to recover the real inverse branches in \eqref{eq:gm}. Both the
threshold for $j$ and any further subsequence may depend on $i$ and
$m$. In Steps~3--5 we use the resulting branches for each $m$ to
approximate the same map $\Phi_i^{-1}$ as $m\to\infty$. The constants
$c,C$, the threshold $m_*$ and the extension width $\delta$ below
depend only on $P$.

\smallskip
\noindent\emph{Step 1. Recover the real intervals for fixed $m$.}
Put $N=n_j+i-m$. We first give estimates valid for every $m\ge1$
and every sufficiently large $N$, with the threshold for $N$
independent of $m$. In particular, we take $N$ large enough that
$\kappa_{\min}\le k_r\le\kappa_{\max}<1$ for every $r\ge N$.
In the $x$-coordinate rescaled by
$(-1)^N h_N^{-1}$, define
\[
 W_l(f_N)=(-1)^N h_N^{-1}Y^{-1}\bigl(A_{l q_N,N+m}^+\bigr),\qquad 1\le l<2^m,
\]
and $W_{2^m}(f_N)=(-1)^N h_N^{-1}Y^{-1}(A_{N+m}^+)$. By Section~\ref{sec:geometry},
$f_N$ maps $W_l(f_N)$ diffeomorphically onto $W_{l+1}(f_N)$ for $1\le l<2^m$,
and the intervals $W_1(f_N),\dots,W_{2^m-1}(f_N)$ have pairwise disjoint
interiors, are disjoint from the interior of
$(-1)^N h_N^{-1}Y^{-1}(A_{N+m})$, and are contained in the
$2^{m-1}$ rescaled level-$(N+m-1)$
intervals $(-1)^N h_N^{-1}Y^{-1}(A_{r q_N,N+m-1})$ ($1\le r\le 2^{m-1}$) inside
$(-1)^N h_N^{-1}Y^{-1}(A_N)$. Iterating Proposition~\ref{prop:margins}(b)
$m-1$ times from $A_N$ gives
\[
 \sum_{l=1}^{2^m-1}|W_l(f_N)|
 \le\theta^{m-1}\frac{|Y^{-1}(A_N)|}{h_N}\le C\theta^m,
\]
and by scale invariance of $d\ell=dx/|x|$ together with
Propositions~\ref{prop:realbounds} and~\ref{prop:margins}(c),
\[
 \sum_{l=1}^{2^m-1}\ell\bigl(W_l(f_N)\bigr)
 =\sum_{l=1}^{2^m-1}\ell\bigl(A_{l q_N,N+m}^+\bigr)
 \le\ell(E_{N+m-1}\cup B_{N+m-1}^+)\le C.
\]
Both sums have bounds uniform in $N$ and $m$. In contrast, the
distance of the individual pieces from zero can shrink with $m$.
For $1\le l<2^m$, disjointness from the central interior and the
bi-Lipschitz bounds on $Y$ give
\[
 \operatorname{dist}(0,W_l(f_N))
 \ge c\,\frac{r_{N+m}}{h_N}
 \ge c'\,\frac{h_{N+m}}{h_N}
 \ge c'\kappa_{\min}^m=:c_m>0,
\]
since $r_{N+m}>a_{N+m}=|Y((-1)^{N+m}h_{N+m})|$.
For fixed $m$ this separates all the noncentral pieces from zero
uniformly in $j$.

Moreover, each $W_l(f_N)$ contains the corresponding level-$m$ orbit interval
of $f_N$, which lies in $[-k_N,1]\subset[-1,1]$. Hence for $m\ge m_*$ (with
$C\theta^{m_*}<\eta/2$), every $W_l(f_N)$ ($1\le l<2^m$) lies in
$[-1-\eta/2,1+\eta/2]\subset(-T_0,T_0)$.

On the central piece we need a uniform margin relative to the
return scale. In level-$(N+m)$ coordinates,
$A_{N+m}^+=[-r_{N+m},r_{N+m-1}]$ contains the orbit hull
$[-a_{N+m+1},a_{N+m}]$ with both margins at least $r_{N+m}-a_{N+m}\ge c\,a_{N+m}$
by Proposition~\ref{prop:margins}(a). Write
\[
 \sigma_{N,m}=(-1)^m h_{N+m}/h_N,\qquad
 I_{N,m}=\sigma_{N,m}[-k_{N+m},1].
\]
In $f_N$ coordinates the hull is $I_{N,m}$. By the bi-Lipschitz
bounds on $Y$, each margin in $W_{2^m}(f_N)$ has length at least
$\gamma|\sigma_{N,m}|$ for some $\gamma>0$ depending only on $P$.
Choose $\delta=\gamma/4$ once for all $m$.

\emph{Passage to the limit in $j$.}
Now fix $m$. By Proposition~\ref{prop:limits},
\[
 \sigma_{N,m}=\prod_{r=1}^m(-k_{n_j+i-r})\longrightarrow s_m,\qquad
 k_{N+m}\longrightarrow\kappa_i,\qquad
 f_N\longrightarrow G\quad\text{in }C^2([-T_0,T_0]).
\]
Since $|s_m|>0$ for this $m$, we may take $j$ so large that
$|\sigma_{N,m}|\ge |s_m|/2$ and the endpoints of $I_{N,m}$ differ
from the corresponding endpoints of $s_m[-\kappa_i,1]$ by less
than $\delta|s_m|/2$. Each margin is then at least $2\delta|s_m|$,
so
\[
 I_{N,m}\subset\operatorname{int} V_{2^m},\qquad
 V_{2^m}:=s_m[-\kappa_i-\delta,1+\delta]\subset W_{2^m}(f_N).
\]
The allowed endpoint error shrinks with $|s_m|$, which is why the
threshold for $j$ may depend on $m$. Increasing $m_*$ if needed, we may
also ensure $V_{2^m}\subset(G(T_0),1)$ for all $m\ge m_*$ (as
$G(T_0)<-\kappa_{i-m}\le-\kappa_{\min}$ and $|s_m|\le\kappa_{\max}^m\to0$).
Pulling $V_{2^m}$ back along $f_N^{2^m-l}$ produces subintervals
$V_l(f_N)\subset W_l(f_N)$ ($1\le l<2^m$). For fixed $m$ pass to a subsequence in $j$ on which
the endpoints of all these intervals converge, and call the limits $V_l$.
Since $f_N\to G$ in $C^2([-T_0,T_0])$, we have $G(V_l)=V_{l+1}$.
All are nondegenerate by backward induction from $V_{2^m}$.
The first $2^m-1$ intervals still have disjoint interiors and lie
in $(-T_0,T_0)$ at distance at least $c_m$ from zero. For each
$1\le l<2^m$, the restriction of $G$ to $V_l$ is therefore a
diffeomorphism. Since $0<|x|<T_0$ on $V_l$ and $G(x)=\Phi(x^2)$
with $\Phi$ strictly decreasing, $V_{l+1}=G(V_l)\subset(G(T_0),1)$.
The same separation gives continuity of $\ell$ under endpoint
convergence. Passing to the limit in the two finite sums gives
\begin{equation}\label{eq:Vbounds}
 \sum_{l=1}^{2^m-1}|V_l|\le C\theta^m,\qquad
 \sum_{l=1}^{2^m-1}\ell(V_l)\le C.
\end{equation}
These are the original bounds for the $W_l(f_N)$, with the same
constants for every $m\ge m_*$. The number $c_m$ enters only in
justifying the passage to the limit.

\emph{Step 2. Identify the branch in the return formula.}
Keep $m$ fixed and use the same subsequence in $j$ as in Step~1.
The images $f_N^l(I_{N,m})$, $1\le l<2^m$, are the rescaled orbit
pieces with indices $l q_N$ and lie in $W_l(f_N)$. Since
$f_N^{2^m}(I_{N,m})=I_{N,m}\subset V_{2^m}$, pulling back along
these branches gives $f_N^l(I_{N,m})\subset V_l(f_N)$.
All the orbit pieces lie in $[-1,1]$, so uniform convergence of
$f_N$ to $G$ gives
\[
 G^l(s_m[-\kappa_i,1])\subset V_l\qquad(1\le l<2^m).
\]
This uses only finitely many iterates for each fixed $m$. Since
$0<\kappa_i<1$, squaring $s_m[-\kappa_i,1]$ gives $[0,s_m^2]$.
Taking $l=1$ therefore gives
\[
 \Phi([0,s_m^2])=G(s_m[-\kappa_i,1])\subset V_1.
\]
Thus \eqref{eq:gm} can be inverted along precisely these branches.
Writing $\Psi_m$ for this inverse of $G^{2^m-1}$, our target identity is
\[
 \Psi_m(s_m\Phi_i(t))=\Phi(s_m^2t)\qquad(0\le t\le1).
\]
This completes the construction for each $m\ge m_*$. From here on
$j$ plays no role. The intervals $V_l$ may be chosen separately
for each $m$. What matters is that the error after division by
$s_m^2$ tends to zero as $m$ grows.

\smallskip
\noindent\emph{Step 3. Replace each inverse outside factor by its secant.}
Now factor the inverse branch $\Psi_m\colon V_{2^m}\to V_1$ of $G^{2^m-1}$ as
\[
 \Psi_m=\psi_1\circ\psi_2\circ\cdots\circ\psi_{2^m-1},\qquad
 \psi_l=Q_l^{-1}\circ\Phi^{-1}\colon V_{l+1}\longrightarrow V_l,
\]
where $Q_l^{-1}$ is the branch of $\pm\sqrt{\cdot}$ mapping
$Q(V_l)\subset(0,T_0^2)$ onto $V_l$. For each $1\le l<2^m$, let
$L_l\colon V_{l+1}\to Q(V_l)$ be the affine bijection agreeing with $\Phi^{-1}$
at the endpoints of $V_{l+1}$, and define
\[
 \tilde\psi_l=Q_l^{-1}\circ L_l\colon V_{l+1}\longrightarrow V_l,\qquad
 \widetilde\Psi_m=\tilde\psi_1\circ\tilde\psi_2\circ\cdots\circ\tilde\psi_{2^m-1}.
\]
Each $L_l$ maps $\C_{V_{l+1}}$ conformally onto
$\C_{Q(V_l)}\subset\C_{(0,\infty)}$, and the signed principal square root $Q_l^{-1}$ maps
$\C_{Q(V_l)}$ univalently into $\C_{V_l}$. Indeed it takes
nonreal points to nonreal points and the real interval
$\operatorname{int}Q(V_l)$ onto $\operatorname{int}V_l$. Hence $\widetilde\Psi_m$
extends to a real-symmetric univalent map
$\widetilde\Psi_m\colon\C_{V_{2^m}}\to\C$.

\emph{Step 4. Estimate the error relative to $|V_1|$.}
The two bounds in \eqref{eq:Vbounds} play different roles. Bounded
total logarithmic length controls the distortion of a composition
of square roots. Small total Euclidean length controls the error
from the secants. By the mean value
theorem and the nonlinearity bound $B$ on $\Phi^{-1}$, for every
$y\in V_{l+1}$ we have
$|\log((\Phi^{-1})'(y)/L_l')|\le B|V_{l+1}|$, so integrating from an endpoint
of $V_{l+1}$ gives
\[
 |\Phi^{-1}(y)-L_l(y)|\le C|Q(V_l)|\,|V_{l+1}|.
\]
The derivative of the signed square root may grow as $V_l$ approaches
zero. Relative to its mean absolute derivative, however, it satisfies
\[
 \frac{\sup_{Q(V_l)} |(Q_l^{-1})'|}{|V_l|/|Q(V_l)|}
 \le \frac{\max_{V_l}|x|}{\min_{V_l}|x|}
 =e^{\ell(V_l)}\le e^C
\]
by \eqref{eq:Vbounds}, uniformly in $m$ and $l$. Thus
\[
 \sup_{V_{l+1}}|\psi_l-\tilde\psi_l|\le C|V_l|\,|V_{l+1}|.
\]
Moreover, each $\tilde\psi_r=Q_r^{-1}\circ L_r$ has
$\operatorname{osc}_{V_{r+1}}\log|\tilde\psi_r'|=\operatorname{osc}_{Q(V_r)}\log|(Q_r^{-1})'|=\ell(V_r)$,
so the chain rule and \eqref{eq:Vbounds} give
\[
 \operatorname{osc}_{V_l}\log\bigl|(\tilde\psi_1\circ\cdots\circ\tilde\psi_{l-1})'\bigr|
 \le\sum_{r=1}^{l-1}\ell(V_r)\le C,
\]
and hence
$\sup_{V_l}|(\tilde\psi_1\circ\cdots\circ\tilde\psi_{l-1})'|\le e^C|V_1|/|V_l|$.
Telescoping $\Psi_m-\widetilde\Psi_m$ over $l=1,\dots,2^m-1$ and noting
$|V_{2^m}|=|s_m|(1+\kappa_i+2\delta)\le C\kappa_{\max}^m$ then yields, for
every $y\in V_{2^m}$,
\begin{equation}\label{eq:telescope}
 |\Psi_m(y)-\widetilde\Psi_m(y)|
 \le\sum_{l=1}^{2^m-1}e^C\frac{|V_1|}{|V_l|}\cdot C|V_l|\,|V_{l+1}|
 \le C|V_1|\Bigl(|V_{2^m}|+\sum_{l=2}^{2^m-1}|V_l|\Bigr)
 \le C|V_1|(\theta^m+\kappa_{\max}^m).
\end{equation}
Similarly, the forward map $G^{2^m-1}$ on $V_1$ has total log-derivative
oscillation bounded by
\[
 \sum_{l=1}^{2^m-1}\bigl(B|V_{l+1}|+\ell(V_l)\bigr)\le C,
\]
since the oscillation for each outside factor equals that
of $\log|(\Phi^{-1})'|$ on $V_{l+1}$. The forward map
takes $\Phi([0,s_m^2])$ onto $s_m[-\kappa_i,1]\subset V_{2^m}$, whose length
is comparable to $|V_{2^m}|$. Therefore
$|V_1|\le C|\Phi([0,s_m^2])|\le C|\Phi'(0)|s_m^2$.

\emph{Step 5. Normalize and take the complex limit.}
Define the normalized univalent maps
\[
 \Upsilon_m(z)=\frac{\widetilde\Psi_m(s_m z)-1}{\Phi'(0)s_m^2},
 \qquad z\in\C_{(-\kappa_i-\delta,1+\delta)}.
\]
The slit plane is now fixed as $m$ varies. Although
$\Phi=\Phi_{i-m}$ varies with $m$, Proposition~\ref{prop:limits}(b)
gives $|\Phi'(0)|\ge m_0$ and $\|\Phi''\|_\infty\le M$ uniformly.
For $z=\Phi_i(t)\in[-\kappa_i,1]$, \eqref{eq:gm} says
$\Psi_m(s_m z)=\Phi(s_m^2 t)=1+\Phi'(0)s_m^2 t+O(M s_m^4)$, so
\eqref{eq:telescope} and $|V_1|\le C|\Phi'(0)|s_m^2$ give
\[
 \sup_{z\in[-\kappa_i,1]}\bigl|\Upsilon_m(z)-\Phi_i^{-1}(z)\bigr|
 \le C(\theta^m+\kappa_{\max}^m)\longrightarrow0\qquad\text{as }m\to\infty.
\]
In particular, $\Upsilon_m(1)\to0$ and $\Upsilon_m(-\kappa_i)\to1$. To see normality, choose a conformal map from the unit disk
onto the slit plane $\C_{(-\kappa_i-\delta,1+\delta)}$ sending $0$
to $1$, and denote the pullbacks of $\Upsilon_m$ by $\Upsilon_m^*$. At the
fixed preimage $w\ne0$ of $-\kappa_i$, the Koebe growth theorem gives
\[
 |(\Upsilon_m^*)'(0)|\,\frac{|w|}{(1+|w|)^2}
 \le |\Upsilon_m^*(w)-\Upsilon_m^*(0)|.
\]
Thus the derivatives at zero are bounded, and the upper growth bound
gives local boundedness on the disk. By Montel's theorem and
Hurwitz's theorem we obtain a locally uniform subsequential limit
on the slit plane, real-symmetric and univalent since its two specified
values are distinct. It extends $\Phi_i^{-1}$.
\end{proof}

\subsection{Identification of the limit by complex bounds and comparison}

\begin{proposition}\label{prop:identify}
Every limit sequence of Proposition~\ref{prop:limits} has $g_i=f$ on $J$
and $\kappa_i=p_*$ for all $i\in\Z$. In particular $0<p_*<1$.
On $[-T_0,T_0]$ all the $g_i$ agree with the same extension of $f$
given by \eqref{eq:limitrenorm}. The full sequence $f_n$ converges to
this extension in $C^2([-T_0,T_0])$, and $k_n\to p_*$.
\end{proposition}

\begin{proof}
Forward convergence of an individual orbit alone would allow
$g_0$ to differ from the fixed point. We will instead find times
$-t_l\to-\infty$ at which $g_{-t_l}$ is already close to the fixed
point in a complex neighborhood. The comparison estimate can then
be applied over an arbitrarily long time interval ending at any
fixed index $i$.

We use three results in the normalization of de Faria, de Melo and
Pinto \cite[Sects.~2--3]{dFdMP06}. Write $R$ for their renormalization
on $J$, and take the set of permutations $\Theta$ to consist of the
single doubling permutation. The set $K_\Theta$ in their Theorem~2.1
then consists of one fixed point $F$ by part~(ii).
Our maps belong to their class $\mathbb V^2$ of normalized maps with
a $C^2$ outside diffeomorphism. Indeed $\Phi_i(0)=1$,
$\Phi_i(1)=-\kappa_i>-1$ and $\Phi_i'<0$. The interval
$[-\kappa_i,\kappa_i]$ maps strictly to its right, and its second
image is $[-\kappa_i,\kappa_i\kappa_{i+1}]$ by \eqref{eq:limitrenorm}.
Thus the return has period two and scale $g_i^2(0)=-\kappa_i$,
so $Rg_i=g_{i+1}$.

\emph{A common complex neighborhood.}
Write $\Omega_a=\{z:\operatorname{dist}(z,J)<a\}$.
Proposition~\ref{prop:epstein} gives a single $a>0$ on which
the $g_i$ extend holomorphically with a uniform bound. To see this,
for $w\in[-\kappa_i,1]$ apply the Koebe quarter theorem to
$\Phi_i^{-1}$ on the disk of radius $\delta/2$ about $w$.
Since $|(\Phi_i^{-1})'(w)|\ge1/M$, its image contains the disk of
radius $\delta/(8M)$ about $\Phi_i^{-1}(w)$. The global inverse on
the univalent image therefore extends $\Phi_i$ to this fixed
neighborhood of $[0,1]$, with modulus at most $1+\delta/2$ there.
Composition with the square gives the assertion. Consequently the
family is precompact in the supremum norm on $\overline{\Omega_\alpha}$
for every $0<\alpha<a$.

\emph{Approach to $F$ at arbitrarily negative times.}
Pass to a diagonal subsequence $m_j\to\infty$ such that
$g_{-m_j+l}\to G_l$ locally uniformly on $\Omega_a$ for each
integer $l\ge0$, extracting also for the outside factors on
the fixed neighborhood of $[0,1]$. The restrictions to $J$
converge in $C^2$.
The bounds on the outside factors persist by the preceding disk
estimate and Cauchy's formula, as do the scale bounds and the
strict separation $g_i(\kappa_i)-\kappa_i\ge c_0$.
Hence $G_0$ belongs to the same factored class with infinite
doubling and $G_l=R^lG_0$.
Sullivan's convergence theorem in \cite[Theorem~2.1(iii)]{dFdMP06}
gives $G_l\to F$ uniformly on $J$. Choosing $j=j(l)$ large enough
that $m_j>2l$ and $\|g_{-m_j+l}-G_l\|_{C^0(J)}<1/l$ gives
$t_l=m_j-l\to\infty$ with $g_{-t_l}\to F$ uniformly on $J$.
Precompactness and the identity theorem give the same convergence
on $\overline{\Omega_\alpha}$ for $\alpha$ sufficiently small,
since $F$ is holomorphic near $J$.

\emph{Comparison.}
Take $\alpha$ smaller than the constant $b$ in
\cite[Lemma~3.2(i)]{dFdMP06}. The maps $g_{-t_l}$ are even,
real-symmetric and holomorphic near $\overline{\Omega_\alpha}$,
with $g_{-t_l}(0)=1$ and $g_{-t_l}'(0)=0$. In the linear coordinates
of \cite[p.~738]{dFdMP06}, the functions $g_{-t_l}-1$ therefore
belong to $\mathbb A_{\Omega_\alpha}$. Indeed, evenness gives a
holomorphic factor through $z\mapsto z^2$, and the factor vanishes
at zero. The functions $g_{-t_l}-1$ converge to $F-1$ in the
supremum norm, so eventually they lie in the ball of radius
$\delta_0$ about $F-1$ in these coordinates.
Writing $\mu_0$ for the modulus constant of \cite[Theorem~3.1]{dFdMP06},
Lemma~3.2(i) there gives a fixed $N$ such that
$R^N g_{-t_l}=g_{-t_l+N}$ and $R^N F=F$ have quadratic-like
extensions of modulus greater than $\mu=\mu_0/2$.
McMullen's estimate in \cite[Theorem~2.2]{dFdMP06} applies to
this pair with the same bounded combinatorics. For each fixed
$i\in\Z$ and all sufficiently large $l$,
\[
 \|g_i-F\|_{C^0(J)}
 \le C(\mu,\Theta)\,\lambda^{t_l-N+i},\qquad 0<\lambda<1.
\]
Letting $l\to\infty$ proves $g_i=F$. This argument uses only
convergence for the single initial map $G_0$ in Sullivan's theorem. The uniform modulus
enters after the orbit has approached the analytic fixed point.

Apply the same argument to the analytic fixed point $U_*$ on
its orbit interval, translating its critical point to zero.
Its critical-value profiles on that interval are constant by
the fixed point equation. Thus $k_n=p_*$ there, so $0<p_*<1$
by Proposition~\ref{prop:limits}. Since $\min D_n\to-1$ and
$\max D_n=1$, the interval $[-p_*,1]$ lies in $D_n$ for all large
$n$. Thus the common limit $F$ agrees with the constant sequence
of profiles on $[-p_*,1]$. Evenness on $J$ gives $F=f$.
Finally \eqref{eq:limitrenorm} determines the values on
$[-T_0,T_0]$ from those on $J$ since $\kappa_{\max}T_0<1$.
Every subsequence has a further subsequence with the same limit
in Proposition~\ref{prop:limits}, proving full convergence.
\end{proof}

\subsection{Fixed domains and completion of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:allprofiles}]
The real bounds \eqref{eq:ratios} and uniform distortion of inverse branches on
central orbit intervals were established in Propositions~\ref{prop:realbounds}
and~\ref{prop:margins}(a), and Proposition~\ref{prop:identify} gives
$k_n\to p_*\in(0,1)$ and $f_n\to f$ in $C^2(J)$.
For fixed $T$, the input interval $(-1)^nh_n[-T,T]$ eventually
lies in the original domain since $h_n\to0$. This domain is
forward invariant, so the returns are independent of the tail extension.

Moreover, for any $T$ with $1\le T<1/p_*$ and all sufficiently large $n$, we
have $-k_n[-T,T]\subset\operatorname{int}(D_n)\subset(-T_0,T_0)$. Because
$H_n([-a_n,a_n])=[-a_{n+1},a_n]$ gives $f_n(D_n)=[-k_n,1]$ with
$-k_n>\min D_n$ (from $a_{n+1}<a_n$) and $1=\max D_n$, we also have
$f_n(-k_n[-T,T])\subset[-k_n,1]\subset D_n\subset(-T_0,T_0)$. Applying the
chain rule to \eqref{eq:renorm} on $[-T,T]$ yields convergence of $f_{n+1}$ in
$C^2([-T,T])$ to
\[
 x\longmapsto -\frac{1}{p_*}\,f\bigl(f(-p_* x)\bigr),
\]
which coincides with $f$ on $J$ by \eqref{eq:limitrenorm}. Finally, conjugating
the restrictions $f_n|_{[-k_n,1]}$ back to $[0,1]$ by the affine bijections
converging to that of $[-p_*,1]$ yields $\mathcal R^n U\to U_*$ in
$C^2([0,1])$.
\end{proof}

\subsection{The response to a change in the critical value}

How much does the return change if we lower the critical value?
A first indication comes from differentiating the return twice at zero.
Since $P'(0)=0$, Theorem~\ref{thm:allprofiles} gives
\[
 (-1)^n h_n (P^{q_n-1})'(P(0))
 =\frac{f_n''(0)}{P''(0)}\longrightarrow\frac{f''(0)}{P''(0)}.
\]
Thus a change of order $h_n^2$ in the first image has a linear
effect of order $h_n$ at the return. The factorization in
Proposition~\ref{prop:limits} gives the entire response curve on
this scale. We measure the decrease of the critical value in units
of $a_n^2=|X_{1,n}|$ and the return in units of $h_n$.

\begin{corollary}\label{cor:response}
Fix $0<\sigma<1$ and a smooth function $\psi$ supported in
$(-\sigma,\sigma)$ with $0\le\psi\le1$ and $\psi=1$ near zero.
For $0\le t\le1$ set
\[
 P_{n,t}(x)=P(x)-t a_n^2\psi(x/h_n),\qquad
 R_n(t)=\frac{(-1)^n}{h_n} P_{n,t}^{q_n}(0).
\]
For all sufficiently large $n$ and all $0\le t\le1$, the inputs
at times $1,\ldots,q_n-1$ lie outside the support of $\psi(\cdot/h_n)$.
Consequently
\[
 P_{n,t}^{q_n}(0)=P^{q_n-1}\bigl(P(0)-t a_n^2\bigr).
\]
Moreover,
\[
 R_n(t)\longrightarrow \Phi_*(t):=f(\sqrt{t})
 \qquad\text{in }C^2([0,1]).
\]
In particular there are constants $0<c<C$ independent of $n,t$
such that, for all large $n$,
\[
 c h_n\le\left|\frac{d}{dt}P_{n,t}^{q_n}(0)\right|\le C h_n
 \qquad(0\le t\le1).
\]
\end{corollary}

\begin{proof}
The first image of zero is $P(0)-t a_n^2\in X_{1,n}$.
We check that the next $q_n-1$ inputs miss the support of the
perturbation. Since $Y$ is differentiable at zero with $Y'(0)>0$
and $a_n=|Y((-1)^n h_n)|$,
\[
 \sup_{|x|\le\sigma h_n}|Y(x)|\le (\sigma+o(1))a_n<r_n.
\]
The support therefore lies inside $Y^{-1}(\operatorname{int} A_n)$.
Every $X_{i,n}$ with $1\le i<q_n$ is disjoint from this open interval.
Induction along these orbit intervals gives the asserted identity,
hence $R_n=\Phi_n^{\mathrm{ret}}$ in the notation of
Proposition~\ref{prop:limits}.

The proof of that proposition gives $C^2$ precompactness of
$\Phi_n^{\mathrm{ret}}$ and a uniform positive lower bound on the absolute
derivatives. Every subsequential limit $\Phi$ satisfies
$\Phi(x^2)=f(x)$ for $0\le x\le1$ by Proposition~\ref{prop:identify}.
This determines $\Phi$ on the whole interval and gives the claimed
convergence and derivative bounds. In particular, regularity at
$t=0$ follows from compactness of the branches, with no need to
differentiate the square root there.
\end{proof}

The $C^2$ norm of the change in the map is comparable to $t$, since
$a_n^2/h_n^2\to-P''(0)/2>0$. The support shrinks with $n$. The
corollary describes one perturbation scale at a time and requires
no doubling assumption on the perturbed map.

\end{document}